\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype,xcolor}
\usepackage[letterpaper,margin=1in,headheight=14pt,headsep=17pt,footskip=29pt]{geometry}
\definecolor{ink}{HTML}{153452}
\definecolor{accent}{HTML}{006C68}
\usepackage[colorlinks=true,allcolors=accent,pdftitle={One-sided computational comparison and witness isolation},pdfauthor={Sebastian Ben Daniel}]{hyperref}
\newtheorem{headline}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\coNP}{\mathsf{coNP}}

\newcommand{\pp}{\mathsf{P/poly}}
\newcommand{\npp}{\mathsf{NP/poly}}
\newcommand{\poly}{\mathrm{poly}}

\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}

\newcommand{\bits}{\{0,1\}}

\newcommand{\topic}[1]{\par\medskip\noindent{\bfseries\color{ink}#1}\enspace}

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\frontmatter}[2]{\thispagestyle{plain}
{\small\sffamily\bfseries\color{accent}#1}\par
\vspace{12pt}
{\fontsize{23}{27}\selectfont\bfseries\color{ink}#2\par}
\vspace{9pt}}

\newcommand{\negl}{\mathrm{negl}}
\newcommand{\preN}{\preceq_{\mathrm{NP}}}

\newcommand{\kl}{D_{\mathrm{KL}}}
\newcommand{\ind}{\mathbf{1}}

\begin{document}

\newcommand{\Gen}{\mathcal G}
\newcommand{\Adv}{\operatorname{Adv}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\High}{\mathsf{High}}
\newcommand{\Low}{\mathsf{Low}}
\newcommand{\Inj}{\operatorname{Inj}}
\newcommand{\Fail}{\operatorname{Fail}}
\newcommand{\MAJ}{\mathrm{MAJ}}
\newcommand{\Inf}{\operatorname{Inf}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Hsub}{H_{\mathrm{sub}}}
\newcommand{\Hlat}{H_{\mathrm{lat}}}
\newcommand{\Wlat}{\mathcal{W}_{\mathrm{lat}}}
\newcommand{\Olat}{O_{\mathrm{lat}}}
\frontmatter{21 DECEMBER 2026}{One-sided computational comparison\\and witness isolation}
{\color{ink}Sebastian Ben Daniel\par}{\small\color{ink}Ben-Gurion University of the Negev\quad\texttt{sebastia@post.bgu.ac.il}\par}

\begin{abstract}
A nondeterministic inverter can always guess and verify a preimage. What if all accepting paths must agree on a single answer? We show that persistent inverse-polynomial failure on some efficient map is equivalent to one-sided pseudorandom generation against nondeterministic circuits. The key step amplifies any inverse-polynomial shortfall from the optimal statistical distinguishing advantage in one direction. On one fixed two-slot experiment, the sharp success threshold $2/3$ characterizes ordinary one-way functions for randomized choice and one-sided generation for nondeterministic selection.

Our second result separates inverse-polynomial from constant error for certifying range nonmembership on uniform inputs. For every prescribed $a(N)=o(\log N)$ we construct an oracle with a secure generator from $m$ to $3m$ bits. At every large length, one factor-two interval of output probabilities carries at least $1/100$ of its mass. Yet every polynomial-time length-preserving map with at most $a(N)$ advice bits admits NP tests with vanishing error along a subsequence. In the same oracle, $O(\log N)$ advice bits suffice for persistent constant hardness. The advice specifies the interval. The separation covers arbitrary adaptive oracle computations.
\end{abstract}

\section{A choice between two witnesses}

Fix a public map $J$ from $n$ to $2n$ bits. Choose the left slot, the right slot, or both with equal probability. Fill each chosen slot with $J$ of an independent uniform seed and each remaining slot uniformly. Retain exactly one slot containing an image. Always choosing the left succeeds with probability at least $2/3$. A nondeterministic algorithm can find every valid slot by guessing preimages. How hard is it to suppress one answer when both are valid?

\subsection{Two main results}

Write $\Gen$ for the existence of a uniform polynomial-time generator stretching by one bit such that no polynomial-size NP test accepts uniform strings noticeably more often than generated strings. Write $X\preN Y$ for this direction of comparison. Selection succeeds when the set of certified valid outputs is a singleton. Public coins are allowed.

\begin{headline}[One-sided comparison and selection]\label{head:A}
Each of the following is equivalent to $\Gen$. In each item, some inverse polynomial $\delta$ works persistently against all polynomial-size NP procedures.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\item For some efficiently samplable $X,Y$, tests have advantage at most $d(X,Y)-\delta$ in the direction $X$ minus $Y$.
\item For some efficient map, single-preimage selection on a random seed's image fails with probability at least $\delta$.
\item For some uniform polynomial-time length-preserving map, tests of range nonmembership err with probability at least $\delta$ on uniform inputs.
\end{enumerate}
\end{headline}
Theorem~\ref{main} proves the first two equivalences and Theorem~\ref{th:window} adds the third. Throughout, a persistent lower bound holds for each polynomial budget at all sufficiently large lengths for that budget.

\topic{A sharp form of the selection result.}
We construct one fixed, unconditional polynomial-time map $J$. Its code is independent of the truth of any cryptographic assumption. For this $J$ each row of the following table is an equivalence (Theorem~\ref{choice}).
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.36\linewidth}>{\raggedright\arraybackslash}p{.59\linewidth}@{}}
\toprule
Hardness assumption & Success is at most $2/3+\negl(n)$ for\\
\midrule
Ordinary one-way functions & Uniform randomized polynomial-time algorithms that choose a slot\\[3pt]
One-sided generators ($\Gen$) & Polynomial-size nondeterministic procedures that retain a set of valid slots and win for a singleton\\
\bottomrule
\end{tabular}
\end{center}
The randomized algorithm need not supply a preimage. In the NP model each surviving slot has a certificate. Both zero and two certified slots count as failures. There is no promise of single-valuedness on other inputs.

\topic{Can uniform range nonmembership have constant error?}
Put $C_P(z)=\ind\{z\notin\im P_N\}$. Under $\Gen$, Theorem~\ref{th:window} gives one map with uniform error at least $N^{-\eta}$ for every fixed $\eta>0$, eventually. Can the loss be removed by estimating output probabilities to within a constant factor?

\begin{headline}[An oracle barrier for constant error]\label{head:B}
For every prescribed nonnegative integer allowance $a(N)=o(\log N)$ there is a Boolean oracle $O$ with the following properties. All machines and circuits have access to $O$. The advice budget applies to the map. NP tests may be nonuniform.
\begin{enumerate}
\item A uniform polynomial-time $G_m:\bits^m\to\bits^{3m}$ satisfies $U_{3m}\preN Y_m=G_m(U_m)$. At every sufficiently large $m$ some integer $0\le j\le m$ satisfies
\[
        \Pr_{y\sim Y_m}\big[2^{-j-1}\le Y_m(y)\le 2^{-j}\big]\ge 1/100 .
\]
\item For every polynomial-time length-preserving map $P$ with at most $a(N)$ bits of advice, there is a polynomial-size NP test family $T$ with
\[
               \liminf_{N\to\infty}\Pr_{z\gets U_N}[T_N(z)\ne C_P(z)]=0 .
\]
In fact, for infinitely many $N=2^{t^2}$ the test accepts every nonmember and has error at most $2^{-t/2}$. For a uniform map the test can be uniform.
\item Some polynomial-time length-preserving map with $O(\log N)$ bits of advice has persistent uniform error at least $10^{-5}$ against every polynomial-size NP test for range nonmembership.
\end{enumerate}
\end{headline}

Truncation gives $\Gen$ in this oracle. Theorem~\ref{head:A} still applies, and $2^{-t/2}=N^{-1/(2t)}$ is consistent with all the lower bounds $N^{-\eta}$ above. The oracle may depend on the prescribed allowance. In item 3 the advice simply identifies a scale $j$ in item 1. Section~\ref{sec:barrier} proves all three assertions in one construction. The implication from $\Gen$ to constant error without advice remains open in the ordinary model.

\subsection{The complexity of choice}

\topic{What would separate the two rows?}
Does ordinary one-wayness imply $\Gen$? On the fixed experiment, any persistent inverse-polynomial failure probability for NP selection would suffice. The implication remains open. A separate oracle construction \cite{five} rules out a fully relativizing proof.

There is a concrete consequence if the implication fails. On the equal mixture of $U_{2n}$ and $J_n(U_n)$, range membership has exact NP certificates and nonmembership would have $\npp$ certificates of average error at most $n^{-c}$ infinitely often, for each fixed $c$. Yet every uniform polynomial-time randomized test would have negligible distinguishing advantage between the two sources. Section~\ref{sec:open} explains why the two tests give complementary answers outside a small exceptional set.

\topic{One-wayness and unique outputs.}
Tzameret and Zhang \cite[Section~6, after Corollary~6.17]{tz} ask how to define one-wayness against nondeterministic algorithms. We propose measuring failure to select \emph{exactly one distinct preimage}. Many proofs of one output are harmless. We show that this criterion captures the polynomial-security version of one-sided generation. Classical single-valued refinement asks for a unique output on every input in the original domain \cite{hnos}. Here the instance and a valid answer are jointly samplable, the procedure can use public coins, and we measure failure over both the sample and the coins. Joint sampling is essential for our converse.

\topic{Dependencies.}
The proofs of Theorems~\ref{head:A} and~\ref{head:B} are independent of the companion manuscripts. We include the hashing argument of Section~\ref{sec:bridge}, the reductions in Section~\ref{sec:window}, and the colored potential argument in Section~\ref{sec:barrier}. The ordinary one-way-function row uses standard results of H{\aa}stad, Impagliazzo, Levin and Luby \cite{hill} and Impagliazzo and Luby \cite{il}. The separate oracle for ordinary one-wayness above and one equivalence in Proposition~\ref{prop:ce-bridge} are cited from companion work.

\topic{Companion paper.}
An earlier working version of this paper also bounded the information that an efficient compression of a one-sided generator must lose, treated the prefix question of \cite{tz}, and characterized $\Gen$ by certified estimation of preimage counts and of conditional statistical distance. Those results are now in the companion paper \cite{comp}.

\subsection{Proof techniques}

\topic{How can a weak loss produce a secure generator?}
For two samplable laws $X,Y$, the largest possible acceptance gap in the direction $X$ minus $Y$ is their statistical distance $d(X,Y)$. Suppose every small NP test falls short by $\delta$, an inverse polynomial. The test may still have advantage $0.99$. Moreover, an NP test for the other direction cannot simply be complemented.

Write $\mu=(X-Y)_+$ and $\nu=(Y-X)_+$. The shortfall is exactly the mass of $\mu$ rejected plus the mass of $\nu$ accepted. By minimax we can restrict these measures to submeasures $\alpha,\beta$ of equal mass $\delta/3$ so that no small NP test appreciably favors normalized $\alpha$ over normalized $\beta$. Otherwise a positive threshold on a short list of NP tests would have shortfall below $\delta$. This argument uses the idea of a hard core \cite{mt}. There may be no efficient way to sample either restriction.

\topic{An entropy gain without sampling the minimax law.}
In the spirit of computational entropy \cite{bsw,vz}, compare three distributions
\[
 M=\tfrac12(X+Y),\qquad R=M+\tfrac14(X-Y),\qquad
 D=M+\tfrac14(\alpha-\beta).
\]
We can sample $M$ and $R$. The comparison gives $D\preN M$, meaning that NP tests cannot appreciably favor $D$ over $M$. At every point $D$ lies between $M$ and $R$, so
\[
 H(D)-H(M)\ \ge\ \kl(M\Vert D)+\E_M\log R-\E_D\log R .
\]
Why does the comparison control the last two terms? Hash the sampler preimages of a point and ask whether any hits zero. Each hit has a positive certificate. Summing hit probabilities over hash lengths estimates the log preimage count to constant error. Applying this to products and dividing by the number of copies makes the error arbitrarily small. Pinsker's inequality now gives an entropy gain of order $\delta^2$.

One hash extracts from the hypothetical higher-entropy source $D$ in the proof. A second hash recovers randomness left in the sampler coins conditional on the actual output of $M$. The gain pays for a bit of stretch. To avoid computing the entropies, run every possible split on independent seeds, expand each candidate and XOR the outputs. Fixing the other candidates turns any test into a translated test on the good candidate, preserving its direction.

\topic{How almost optimal tests select one word.}
If $\Gen$ fails, a suitable test can approach the statistical optimum. To draw a hidden word $W$ given an observation $Z$, compare the next-bit probability $p$ with a random grid threshold $r$. From one genuine joint sample we construct a binary label with conditional bias $p-r$. Testing the label against its flip forces exactly the correct bit to have a proof, except near ties or where the test incurs substantial loss. One comparison covers all positions. We need accuracy only along the ideal posterior path. Any other proposed word first leaves that path at a bit for which it has no proof.

\topic{Where the choice bound comes from.}
In the $t$-pair game, move from one planted slot to two, one pair at a time. Ask whether some certified tag chooses the originally planted side. This is a positive test. After the change the old side is an independent fair bit, so a singleton answer misses it half the time. Summing these losses over the $t$ changes gives the weights and the threshold $2/(t+2)$ in Theorem~\ref{choice}.

\topic{Why logarithmically many extra seed bits matter.}
On uniform inputs we compare a small multiple of uniform mass with the output law of a map. A single preimage then pays for an inverse-polynomial fraction of a point's uniform mass as long as the seed surplus is $O(\log n)$. In the reverse direction two hashes spread hard instances across the cube. Above the window an oracle hides one key in each occupied row. A second oracle inverts computations that treat sufficiently long keys as absent. To bound the power of NP proofs that inspect many rows, we expose a random subset of rows last. On a blank row, a fixed accepting proof usually survives the insertion of a random key. Section~\ref{sec:window} makes this argument simultaneous over all polynomial-size circuits.

\topic{Why constant error presents a different obstacle.}
In Theorem~\ref{head:B} the oracle generator uses random sets of labels of different sizes. Each seed address has a hidden color and each color has its own set of labels. Changing those sizes changes the image of any proposed map. We track the expected number of occupied outputs after retaining a small random fraction of the seeds. If many outputs can be obtained by placing the same label at many alternative addresses, shrinking the label set decreases this potential. A random walk chooses sizes for which the total possible decrease is small, while keeping a constant fraction of colors at one size.

The oracle issues a secret certificate for nonmembership. It can also issue a certificate at a few image points, where a marked alternative address justifies it. These deliberate errors let us preserve an accepting proof by protecting only two computations. To test security we hide a sample of generator labels among genuine blank entries. Restoring a single entry can invalidate many proofs selected on the visible table. We record its address and label, forbid the same obstruction everywhere, and choose new proofs. A long record requires many distinct, unlikely restorations. A short record leaves enough concentration to compare the hidden sample with uniform inputs. The two estimates use different orders of conditioning.

\topic{Other consequences.}
The sharp threshold for $t$ pairs is $2/(t+2)$, including for two encodings with opposite limiting isolation probabilities under linear hashing. For full preimages and planted sparse bounded-occurrence 3-CNFs we obtain an upper bound $O(R^{-1+\varepsilon})$ for each fixed $\varepsilon>0$ (Corollary~\ref{iso} and Theorem~\ref{sparse}). Section~\ref{sec:weak} gives the optimal entropy gain from a single test density. Section~\ref{sec:constant} relates the uniform question to hard singleton fibers and time-bounded Kolmogorov complexity. Without length preservation we also obtain error $1/2-n^{-1/16}$ in $\coNP/O(\log n)$ by monotone amplification.

\section{Definitions and results}

All logarithms are binary except $\ln$. $U_m$ denotes the uniform law on $m$ bits. Samplers run in polynomial time on $1^n$ with a uniform polynomial-length tape. Lengths are fixed efficiently computable functions of $n$ and unused bits are permitted. We allow a separate circuit version with polynomial-size samplers. Tests are nonuniform nondeterministic Boolean circuits, with witness length counted in size. The value of a test is one if some witness is accepted. Write
\[
  \Adv_T(X,Y)=\Pr[T(X)=1]-\Pr[T(Y)=1],
  \qquad d(X,Y)=\tfrac12\sum_z|X(z)-Y(z)|.
\]
We use $X(z)$ for point probabilities. Write $X\preN Y$ if for every polynomial size bound the maximum positive advantage over these tests is negligible. Randomized tests with independent coins are included by averaging. The order is preserved under polynomially many independent copies and efficient randomized processing. For copies, hybridize one coordinate at a time, fixing all other values. No algorithm to sample those other coordinates is needed. Circuits may use different fixed data at every length.

A bound is \emph{persistent} when it holds for all sufficiently large lengths. For hardness there exists a fixed inverse polynomial $\delta$ such that, for every polynomial size bound, for all sufficiently large $n$, every candidate within the bound fails with probability at least $\delta(n)$. For uniform adversaries, quantify over each fixed probabilistic polynomial-time machine instead. The security parameter is supplied to algorithms.

\begin{definition}[One-sided generator]\label{gen}
Write $\Gen$ for the assertion that there exists a uniform polynomial-time $G_n:\bits^n\to\bits^{n+1}$ with $U_{n+1}\preN G_n(U_n)$. The circuit version allows $G$ in $\pp$. We call this polynomial security. Rudich's super-bit \cite{rud} uses a circuit generator with stretched-exponential security. These two strengths are kept separate.
\end{definition}

\begin{definition}[Selection and inversion]\label{sel}
A sampler draws $(Z,W)$ where $W$ is a valid answer for $Z$ in a polynomially balanced NP relation. An NP procedure has a public random tape $r$ and outputs the set of distinct strings $w$ with a valid relation certificate and an accepting computation on $(Z,r,w)$. It succeeds if this set has size exactly one. For inversion of a map $F$ take $W$ uniform, $Z=F(W)$, and accept an offered $w$ only if $F(w)=Z$. In all cases the observer sees $Z$ and its own coins. The sampler's private tape is hidden.
\end{definition}

An ordinary one-way function is a uniform polynomial-time map on uniform $n$-bit inputs for which every fixed uniform PPT algorithm, given $1^n$ and the image, finds any valid preimage with negligible probability. Throughout, a negligible upper bound for uniform adversaries is allowed to depend on the algorithm. For nonuniform security it may depend on the polynomial size bound. The assumption of a uniform evaluator is retained unless explicitly changed.

\begin{theorem}[Characterizations]\label{main}
The following assertions are equivalent.
\begin{enumerate}
\item $\Gen$ holds.
\item Some efficiently samplable $X\preN Y$ have persistent inverse-polynomial statistical distance.
\item Some efficient samplers $X,Y$ and fixed inverse polynomial $\delta$ satisfy
\[
                \Adv_T(X,Y)\le d(X,Y)-\delta
\]
persistently against every polynomial bound on NP tests.
\item For some efficient sampler $F$ the predicate $|F^{-1}(y)|=1$ is persistently hard for NP tests under $y=F(U)$. We may require an efficient right inverse, and every nonsingleton fiber may be required to be exponentially large.
\item Some efficient map is persistently hard to invert by selecting a single preimage, as in Definition~\ref{sel}. The map may additionally be required to be an ordinary one-way function.
\item Some jointly samplable two-choice problem is persistently hard for NP selection. We may require the explicit experiment of Section~\ref{sec:game}, with success at most $2/3+\negl(n)$.
\end{enumerate}
In item 4 the positive answer means \emph{singleton}. The opposite orientation is easy on the support by guessing two distinct preimages. In items 5 and 6 an inverse-polynomial failure probability suffices. The equivalences also hold with circuit samplers and a circuit generator, allowing the experiment to depend on that generator and the forward map in item 5 to be a circuit family.
\end{theorem}

\topic{The quantifiers on the negative side.}
If $\Gen$ fails, then for every fixed efficient pair and every $c$ there is a polynomial bound admitting advantage at least $d-n^{-c}$ at infinitely many lengths. Likewise, each fixed selection problem admits success $1-n^{-c}$ infinitely often, for each desired $c$. The size bound and the infinite set of lengths may both depend on the requested accuracy. When several comparisons are needed at once, we combine them into a single samplable pair.

\section{Amplifying a shortfall from statistical optimality}\label{sec:gap}

We prove the cycle $1\Rightarrow2\Rightarrow3\Rightarrow1$. The first implication uses $X=U_{n+1}$ and $Y=G_n(U_n)$, with $d(X,Y)\ge 1/2$ by support size. The second is immediate, with a smaller gap. For the converse, the tests may already distinguish the distributions extremely well. We only need a persistent loss compared to the best event, which has advantage $d(X,Y)$.

\subsection{Locating the missing mass}
For any pair at a fixed length put
\[
       \mu=(X-Y)_+,\qquad \nu=(Y-X)_+ .
\]
These disjoint measures each have mass $d=d(X,Y)$. For every Boolean test,
\begin{equation}\label{eq:regret}
         d-\Adv_T(X,Y)=\mu(T=0)+\nu(T=1).
\end{equation}

\begin{lemma}[Restricting both signs]\label{trim}
Under item 3 of Theorem~\ref{main}, there are submeasures $\alpha\le\mu$ and $\beta\le\nu$ of common mass $a=\delta/3$ with $\alpha/a\preN\beta/a$. They may be inefficient to sample.
\end{lemma}
\begin{proof}
For a fixed polynomial size bound $S$ and inverse-polynomial tolerance $\tau$, play the finite-dimensional minimax game in which a test maximizes and the two submeasures minimize
$\langle T,\alpha-\beta\rangle/a$. If the value exceeds $\tau$, a convex mixture of tests separates all permitted submeasures by more than $\tau$. Take an empirical average $V$ of $O((m+1)/\tau^2)$ tests from the mixture where $m$ is the string length. Hoeffding's inequality and a union bound over all $2^m$ inputs give a fixed average approximating the mixture everywhere within $\tau/4$. The strict separation survives.

Take the lowest $a$ mass of $\mu$ by $V$ and the highest $a$ mass of $\nu$, splitting boundary atoms if necessary. The average of the former exceeds the average of the latter. Thus the upper endpoint $u$ of the former strictly exceeds the lower endpoint $v$ of the latter. The test $V\ge u$ misses at most $a$ mass of $\mu$ and accepts at most $a$ mass of $\nu$. An NP verifier guesses the requisite number of distinct test indices and an accepting witness for each. Equation~\eqref{eq:regret} now gives regret at most $2a<\delta$, impossible at all sufficiently large lengths for this polynomial size.

For each fixed $j$ take $S=n^j$ and $\tau=n^{-j}$. The preceding argument gives value at most $\tau$ eventually. Choose $j=j(n)\to\infty$ sufficiently slowly and use the minimizing submeasures at those budgets. Finitely many exceptional lengths are irrelevant. This choice enters only the proof.
\end{proof}

\topic{Unequal masses.}
The proof uses only the lower bound $\mu(T=0)+\nu(T=1)\ge\delta$ for all small tests. It therefore applies also to disjoint subprobability measures of unequal mass. The two constant tests ensure that each measure has mass at least $\delta$. We use this form in Section~\ref{sec:conp-amp}.

\subsection{Converting an ordered perturbation into entropy}

\begin{lemma}[Positive certificates for log mass]\label{log}
If $D\preN M$ and $R$ is sampled by polynomial-size circuits and is positive on the two supports, then
\[
                    \E_D\log R\le \E_M\log R+\negl(n).
\]
No sampling hypothesis on $D$ or $M$ is required.
\end{lemma}
\begin{proof}
For each $z$ in the support of $R$ let $N(z)$ count preimages under the sampler on $r$ bits. For $j=1,\ldots,r$, hash the preimages to $j$ bits by a random binary affine hash. The event of a preimage hitting zero has an NP certificate. The number of hits has mean $\lambda=N(z)2^{-j}$ and second moment at most $\lambda+\lambda^2$. Hence the event probability lies between $\lambda/(1+\lambda)$ and $\min(1,\lambda)$. Summing over $j$ gives $\log N(z)+O(1)$, by summing the two geometric tails around $\lfloor\log N(z)\rfloor$.

Apply the same construction to $R^{\otimes t}$ for any polynomial $t$. The log preimage count on a tuple is $tr+\sum_i\log R(z_i)$. Each of the $tr$ events obeys the comparison on products, by fixing the hash and the other coordinates. Thus $\E_D\log R-\E_M\log R\le O(1/t)+\negl(n)$. A sufficiently large fixed polynomial $t$ rules out any claimed inverse-polynomial violation on infinitely many lengths.
\end{proof}

\begin{proposition}[Entropy gain]\label{tilt}
Item 3 of Theorem~\ref{main} gives a samplable $M$ of the same uniformity as $X,Y$ and a possibly unsamplable $D$ with
\[
  D\preN M,\qquad \tfrac12 M\le D\le\tfrac32 M,\qquad
  H(D)-H(M)\ge\frac{\delta^2}{72\ln 2}-\negl(n).
\]
\end{proposition}
\begin{proof}
Define three laws
\[
 M=\tfrac12(X+Y),\qquad R=M+\tfrac14(X-Y),\qquad
 D=M+\tfrac14(\alpha-\beta).
\]
$M,R$ are efficient mixtures. The signed difference $D-M$ is a positive multiple of the comparison of Lemma~\ref{trim}. This gives $D\preN M$. At each point $D$ lies between $M$ and $R$, which gives the multiplicative bounds and the pointwise inequality
\[
                 (M-D)\log D\ \ge\ (M-D)\log R
\]
on their common support. The sign reverses precisely where needed. Therefore
\begin{align*}
 H(D)-H(M)
  &=D_{\rm KL}(M\Vert D)+\sum_z(M(z)-D(z))\log D(z)\\
  &\ge D_{\rm KL}(M\Vert D)+\E_M\log R-\E_D\log R\\
  &\ge \frac{2}{\ln2}d(M,D)^2-\negl(n).
\end{align*}
Use Lemma~\ref{log}, Pinsker's inequality in bits and $d(M,D)=a/4$. This proves the stated gain.
\end{proof}

\subsection{Recovering randomness from the preimages}\label{split}
We give the construction because efficiently sampling $D$ would be an unjustified step. Only $M$ is sampled.

\begin{lemma}[Extraction from a comparison]\label{extract}
Suppose $M=F(U_r)$ has $m$-bit outputs, $D\preN M$ and $H(D)\ge H(M)+8\xi$ for a fixed inverse polynomial $\xi$ at all large lengths. Then $\Gen$ holds for uniform $F$. For circuit samplers the conclusion is the circuit version of $\Gen$.
\end{lemma}
\begin{proof}
Pad so $r\ge m$. Choose a polynomial $t$ with $t\xi^2/(r+m+n+1)^2\ge100n$. Put $b=tr$ and choose an integer $k$ in the interval
\[
           t(H(M)+3\xi)+1\ \le k\le\ t(H(D)-3\xi).
\]
It exists for large lengths. We remove the choice below. Write $\ell=b+1-k$. With independent uniform affine hashes $h_1,h_2$ on $tm$ and $b$ bits respectively, both having $b+1$ output rows, form the candidate
\begin{equation}\label{eq:split}
   (u,h_1,h_2)\ \longmapsto\
   \left(h_1,h_2,[h_1(F^{\otimes t}(u))]_k,[h_2(u)]_\ell\right)
\end{equation}
where $u$ has $b$ bits and brackets denote a prefix. All matrices and offsets are copied. Every candidate has the same seed length $s$ and stretches by one.

For $D$ truncate surprise $-\log D(z)$ at $m+n$. The loss in its expectation is at most $2^{-n}/(e\ln2)$, by maximizing $p\log(2^{-m-n}/p)$ over small atoms and summing. For $M$ surprise is at most $r$. By Hoeffding, except with probability $2^{-\Omega(n)}$, a draw from $D^{\otimes t}$ has probability at most $2^{-t(H(D)-2\xi)}$, and a draw $y$ from $M^{\otimes t}$ has probability at least $2^{-t(H(M)+\xi)}$.

An independent affine hash to $j$ bits applied to a source of maximum atom $2^{-a}$ gives distance at most $\tfrac12\sqrt{2^{j-a}}$ from uniform, even given the hash. This follows by bounding expected collision probability by $2^{-j}+2^{-a}$ and applying Cauchy--Schwarz. Unused independent rows do not change the bound. Conditioning $D^{\otimes t}$ on its good event costs exponentially little and at most doubles the atom bound. Thus $h_1$ extracts $k$ nearly uniform bits from this source. Given a typical $y=F^{\otimes t}(u)$, the seed $u$ is uniform on at least $2^{b-t(H(M)+\xi)}$ preimages. Consequently $h_2$ extracts $\ell$ nearly uniform bits even given $y$.

Let $B(S)$ be the output experiment in \eqref{eq:split} with $S^{\otimes t}$ in the first hash and independent uniform bits in the last block. We have
\[
 U_{s+1}\ \approx_{\rm stat}\ B(D)\ \preN\ B(M)\
                   \approx_{\rm stat}\ \Law(G_k(U_s)).
\]
Both statistical errors are exponentially small. The middle comparison uses only independent randomness and efficient postprocessing.

Run all $b+2$ candidates on independent seeds of length $s$. Expand each to $(b+2)s+1$ bits by iterating the one-bit extension, retaining one bit and feeding the other $s$ bits forward. A good candidate stays secure by a hybrid replacing a generator step on a uniform state and running the same continuation. Every step has the required orientation. XOR the expanded outputs. Fixing the other seeds translates a test on the good candidate by a fixed string. This preserves uniformity and requires no complement. Neither entropy, the good index nor $D$ enters the algorithm.

Pad the total seed length to $n^C$ for a sufficiently large fixed integer $C$ by copying extra seed bits. At length $N$ use $n=\lfloor N^{1/C}\rfloor$ and copy any further surplus. A violating circuit at any of the polynomially many intervening lengths could fix the surplus and give a violating circuit at the old index. This yields a uniform map at all lengths when $F$ is uniform.
\end{proof}

Proposition~\ref{tilt} and Lemma~\ref{extract} prove $3\Rightarrow1$ in Theorem~\ref{main}. In particular even a pair whose optimal one-sided NP test is only $1/n^{10}$ below the statistical optimum, persistently over polynomial budgets, would suffice.

\section{From almost optimal tests to posterior sampling}\label{sec:post}

For a random variable $W$ sampled jointly with $Z$, a posterior draw means an independent sample from the conditional law of $W$ given the observed $Z$. To handle a nondeterministic algorithm, interpret its output as $\bot$ when the set of distinct proposed strings is empty or has size greater than one. This convention is only for evaluating a law. The algorithm itself need never detect that event.

\begin{theorem}[Posterior sampling]\label{posterior}
If $\Gen$ fails, then for every efficiently sampled $(Z,W)$ with $|W|=\ell(n)$ polynomially bounded, and every fixed $c$, there are randomized polynomial-size nondeterministic procedures whose joint output law with $Z$ is within $n^{-c}$ of $(Z,W)$ at infinitely many lengths. The probability of $\bot$ is included in the error.
\end{theorem}
\begin{proof}
Pad $W$ to a positive power-of-two length $\ell$ with fixed trailing zeros. Fix $\eta=n^{-c}/(10\ell)$, $\zeta=\eta^2$ and the least power of two $M\ge1/\eta$. We make a single pair of efficient distributions for all positions and prefixes. Choose $i$ uniformly from $1,\ldots,\ell$, draw $(Z,W)$, put $w=W_{<i}$, and let $r$ be uniform on the grid $\{0,1/M,\ldots,(M-1)/M\}$ with $M$ points. The context is $v=(Z,i,w,r)$. Write
\[
                 p=\Pr[W_i=0\mid Z,W_{<i}=w].
\]
It need not be computed. Make a new binary label $B$ as follows. If $W_i=0$, set $B=0$ with probability $1-r$ and otherwise toss a fair coin. If $W_i=1$, set $B=1$ with probability $r$ and otherwise toss a fair coin. Then
\[
                 \Pr[B=0\mid v]-\Pr[B=1\mid v]=p-r.
\]
Use the laws $X=(v,B)$ and $Y=(v,1-B)$. At each context the optimal positive event accepts exactly the favored label, with a free choice at a tie. If a test on the two labels accepts the wrong singleton, both labels or neither, its local loss is at least $|p-r|$ times the context probability.

By the already proved equivalence of items 1 and 3, at accuracy $\zeta$ one polynomial-size NP test $T$ has regret at most $\zeta$ infinitely often. The probability that its proposed set is not the desired singleton, breaking ties in favor of bit $1$, is at most
\[
                      \zeta/\eta+2\eta+2/M.
\]
Indeed outside distance $\eta$ from the threshold use the weighted regret bound. Inside, use the grid size.

On input $Z$ choose a fresh grid value at every position. Nondeterministically propose a full word and certify $T(v,W_i)=1$ at each step using the prefixes of that word. To analyze it, couple the grid values with independent continuous uniform numbers by rounding down. The ideal posterior walk uses the continuous comparison with $p$. At each ideal prefix the rounding costs at most $1/M$. The ideal prefix has exactly its true sampling law, and the next coin is independent. Thus the probability of any discrepancy or nonsingleton decision along this one ideal path is at most
\[
                  \ell(\zeta/\eta+2\eta+3/M).
\]
On the good event the ideal word has a proof. At the first position $i$ where another proposed word differs, the two words give the same context $v=(Z,i,W_{<i},r_i)$. Only the ideal bit $W_i$ has a $T$-certificate there. Thus the alternative word has no proof, regardless of the test's behavior at later prefixes. With the chosen parameters the error is at most $6\ell\eta<n^{-c}$. Removing padding proves the assertion.
\end{proof}

Taking $W$ to be the sampler coins gives distributional inversion with exactly one distinct selected answer except with small average error. For a jointly sampled valid answer one may additionally verify validity. Any failure of validity already belongs to the coupling error. This proves $5\Rightarrow1$ and $6\Rightarrow1$ in Theorem~\ref{main}.

\begin{corollary}[Recognizing singletons]\label{singleconv}
If $\Gen$ fails, every sampler $F$ admits NP tests of $|F^{-1}(y)|=1$ with error at most $n^{-c}$ under its own output law infinitely often, for each fixed $c$.
\end{corollary}
\begin{proof}
Draw $h=\lceil(c+2)\log n\rceil+1$ independent posterior tapes for the coins of $F$. Accept if a common valid preimage has a proof on every tape. On a singleton all ideal samples agree. In a fiber of size at least two independent ideal samples all agree with probability at most $2^{1-h}$. Couple the samples conditionally independently given $y$ using Theorem~\ref{posterior} at accuracy $n^{-c-3}$. A union bound suffices even if the actual machine has many outputs on a bad tape. Fix the tapes by averaging over $y$. This gives a single nonuniform NP test.
\end{proof}

\section{One fixed experiment for both notions of hardness}\label{sec:game}

\begin{lemma}[Universal map]\label{univ}
There is one fixed polynomial-time $J_n:\bits^n\to\bits^{2n}$ with both properties below.
\begin{enumerate}
\item If ordinary uniform one-way functions exist, $J_n(U_n)$ is pseudorandom against uniform PPT tests.
\item If $\Gen$ holds, $U_{2n}\preN J_n(U_n)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Enumerate deterministic machines with integer exponents $d\ge2$, using an efficient enumeration in which the first $n$ entries have descriptions and exponents of size at most $O(n)$ and the exponents are given in unary. For each of the first $\lfloor\sqrt n\rfloor$ entries use an independent state of $k=\lfloor n^{1/d}\rfloor$ bits. The total fits in $n$ bits. Ignore unused bits. Simulate the machine on its state as a $k$ to $k+1$ map with an $n$-step clock on the simulated machine, using a fixed fallback on timeout or malformed output. Iterate to $2n$ bits and XOR all candidates.

For an actual secure uniform one-bit generator, some fixed machine and sufficiently large $d$ simulate it exactly for all large $n$. At $k$ the new length $n$ lies between $k^d$ and $(k+1)^d-1$. In the NP case a hybrid and fixing the other candidates and the auxiliary randomness give the required reduction, as in Lemma~\ref{extract}. In the ordinary case start with the one-bit generator from H{\aa}stad, Impagliazzo, Levin and Luby \cite{hill}. Uniformity requires a small extra step. For fixed $k$, try every intervening $n$, hybrid position and sign. Each produces a uniform test on a $k+1$ bit challenge, with other candidates sampled directly. The signed gaps can be estimated on fresh uniform and generated examples. If the original gap were inverse polynomial infinitely often, some hybrid would have a fixed inverse-polynomial gap infinitely often. Estimate all candidates to one quarter of that bound with joint failure probability less than one tenth of the bound, by Hoeffding and a union bound. Use the best estimate on the actual challenge. This contradicts ordinary security without advice.
\end{proof}

Put $Y=J_n(U_n)$ and $U=U_{2n}$. A string is valid if it belongs to $\im J_n$. Throughout, a uniform slot is accidentally valid with probability at most $2^{-n}$. For nonuniform generator statements one may instead expand the given nonuniform generator to $2n$ bits by iteration.

\subsection{A surjection with a public preimage}
On one branch bit and a $2n$-bit string define
\[
 F_n(0,y)=y,\qquad F_n(1,xv)=J_n(x),\qquad |x|=|v|=n .
\]
Always reveal the canonical preimage $(0,y)$, which is already computable from $y$. The randomly drawn branch is private. Under uniform sampler coins the output law is $(U+Y)/2$ and
\begin{equation}\label{eq:fiber}
                       |F_n^{-1}(y)|=1+2^n|J_n^{-1}(y)|.
\end{equation}
Thus the promise is automatic on every input. The sampler is a surjection with an efficient right inverse even if $J_n$ is hard to invert.

\begin{theorem}[One fixed multiplicity question]\label{one}
For the fixed $F_n$, the bound $1/2+\negl(n)$ on success in recognizing singleton fibers under $F_n(U_{2n+1})$ is equivalent to ordinary one-way functions for uniform PPT tests, and to $\Gen$ for nonuniform NP tests. In each case the weaker requirement of persistent inverse-polynomial error is already equivalent.
\end{theorem}
\begin{proof}
For a test $T$ accepting on a singleton, its success is
\[
 \frac12+\frac12\Adv_T(U,Y)
       +\frac12\E_{y\sim U}[\ind_{y\in\im J_n}(1-2T(y))].
\]
The last summand has magnitude at most $2^{-n-1}$. Lemma~\ref{univ} gives both upper bounds. Corollary~\ref{singleconv} gives the NP converse. For PPT, absence of one-way functions implies, by Impagliazzo and Luby \cite{il}, distributional inversion to each prescribed inverse-polynomial accuracy infinitely often. Use independent posterior draws as in Corollary~\ref{singleconv}, this time testing equality directly. Here $F_n$ is already indexed by odd input lengths. On the intervening even length ignore one extra input bit, transferring any successful inversion back to the preceding odd length. One of the two parities occurs infinitely often among successful lengths. Fix that parity in the algorithm. Removing an unused seed bit preserves the statistical bound by postprocessing.
\end{proof}

\subsection{Selecting exactly one projected witness}
For $t\ge1$ generate $t$ pairs of independent slots. At stage $j\in\{0,\ldots,t\}$ the first $j$ pairs have law $(Y,Y)$. In every other pair put $Y$ in a fresh fair position $c_i$ and $U$ in the other. The observation $Z$ includes only the slots. A valid tag $b\in\bits^t$ chooses a valid slot in each pair. The set of valid tags is a nonempty affine subcube. The sampler can retain a correct tag and all its preimages privately. Choose the stage by
\[
                  w_0=\frac2{t+2},\qquad
                  w_j=\frac1{t+2}\quad(1\le j\le t).
\]
Use dyadic probabilities with total variation error at most $2^{-n}$ for a bounded-tape implementation. When $t=1$ the three equally likely cases are $(Y,U),(U,Y),(Y,Y)$.

\begin{theorem}[Sharp choice threshold]\label{choice}
For each fixed positive polynomially bounded and efficiently computable $t=t(n)$, on this fixed experiment the following are equivalent in each row.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Assumption & Procedures with success at most $2/(t+2)+\negl(n)$\\
\midrule
Ordinary one-way functions & Uniform PPT outputting one tag\\
$\Gen$ & NP procedures selecting exactly one valid tag\\
\bottomrule
\end{tabular}
\end{center}
The bounds are attained up to negligible error. In either row, persistent inverse-polynomial failure already implies the assumption. For $t=1$ the sharp threshold is $2/3$.
\end{theorem}
\begin{proof}
For a PPT procedure first score agreement with the forced tags at indices $i>j$. This changes the true success by at most $t2^{-n}$. The new event is efficiently decidable given the hidden tags. Replace all the slots by uniform strings by ordinary pseudorandomness. Equivalently, hybridize in a uniformly random position amongst $2t$ slots, making dummy changes for already uniform slots. This retains the signed average advantage divided by $2t$ and is uniform. In the resulting experiment the forced tags are independent of the observation, giving the score
\[
        \frac{2\cdot 2^{-t}+\sum_{j=1}^t2^{-(t-j)}}{t+2}
                                 =\frac2{t+2}.
\]
Always outputting the all-zero tag attains this value up to the accidental-validity and rounding errors.

For the NP case let $q_j$ be the probability that at least one valid tag is offered and $a_j$ the probability that exactly one is offered at stage $j$. Fix $i=j+1$. Test whether some offered valid tag has $b_i=c_i$. This is a positive test by guessing the tag, its proof and preimages of all chosen slots. At stage $j$ its probability is at least $q_j-2^{-n}$. Replace the other member of pair $i$ by $Y$, hardwiring the remaining data and averaging. The probability can decrease by at most a negligible $\epsilon$ by the comparison. At stage $j+1$ the old $c_i$ is now fair and independent of the observation and output. A singleton hits it with probability $1/2$. Thus
\[
                    q_j-2^{-n}-\epsilon\le q_{j+1}-a_{j+1}/2 .
\]
A common negligible bound suffices by nonuniformity. Sum over $j<t$ and use $a_0\le q_0$ and $q_t\le1$ to get
\[
                     2a_0+\sum_{j=1}^t a_j
                         \le 2+2t(2^{-n}+\epsilon).
\]
This proves the desired weighted bound. Offering only the all-zero tag, with validity proofs, attains it. The telescope is the positive-test step behind the projected-choice bound $2/(k+2)$ of \cite{blocks}, whose nonuniform version uses $\coNP\not\subseteq\npp$ in place of $\Gen$. The choice of weights converts it to an average-case equality under a samplable law.

If $\Gen$ fails, Theorem~\ref{posterior} recovers a single valid tag with arbitrarily small inverse-polynomial error infinitely often. If ordinary one-way functions fail, apply distributional inversion to the map from sampler coins to the slots, then read the planted tag from the recovered coins. A valid preimage always gives a valid tag. For explicit length indexing, at input length $N$ use parameter $n=\lfloor N^{1/C}\rfloor$ and ignore surplus bits, choosing $C$ large enough. Given the observation at $n$, try the inverter for every $N$ in that polynomial window and keep the first seed that reproduces the observation. On infinitely many $n$ one of the lengths has the required success. We need only a valid tag in this step.
\end{proof}

\subsection{The same hard problem at both hashing extremes}\label{sec:bridge}

How much of the obstruction is in the geometry of the witnesses? The experiment of Theorem~\ref{choice} answers this question for projected witnesses. A projected witness is a tag, with slot preimages serving only as proofs. A hash acts on the tag coordinates, with no access to the proofs. For a nonempty witness set $A$ of size $2^j$ write $\sigma(A)$ for the probability that a uniform binary linear map to $j$ bits isolates a uniform point of $A$. Equivalently this is the probability of exactly one witness in a uniform bucket. We allow $j=0$.

\begin{theorem}[Changing the geometry while preserving selection]\label{th:bridge}
Use the same public observations and the same planted tags as in Theorem~\ref{choice}, with $t\to\infty$ polynomially bounded. There are two fixed polynomial-time encodings into $4t-2$ bits, both readable by projection onto the first $t$ bits, with the following properties.
\begin{enumerate}
\item The two encoded witness sets $A_0,A_1$ always have the same power-of-two cardinality. $A_0$ is an affine space. $A_1$ contains no four distinct points summing to zero.
\item Writing $j=\log|A_0|$, one has
\[
 \sigma(A_0)=\prod_{i=1}^j(1-2^{-i}),\qquad
 \sigma(A_1)\ \longrightarrow\ 1/\mathrm e
 \quad\text{as } j\to\infty .
\]
In the sampled experiment $j\to\infty$ in probability. For $A_1$ the empirical bucket distribution of a single count-matched hash converges in total variation to $\Pois(1)$ in probability.
\item Under $\Gen$, for either encoding the optimal polynomial-size NP selection success is $2/(t+2)$ up to negligible error. Even predicting the exact $j$ by an NP procedure required to give a unique integer has the same sharp bound.
\end{enumerate}
\end{theorem}

\begin{proof}
Identify tags with binary polynomials $u$ of degree less than $t$. Use the two encodings
\[
 E_0(u)=(u,0^{3t-2}),\qquad E_1(u)=(u,u^3)
\]
with ordinary multiplication in $\F_2[X]$ and zero padding to $3t-2$ coefficients. Both encodings are uniform and injective. The valid tags are a subcube even in the presence of accidental valid slots. For the second encoding, a zero sum would have first coordinates $a,b,c,a+b+c$ and last-coordinate sum
\[
 a^3+b^3+c^3+(a+b+c)^3=(a+b)(a+c)(b+c).
\]
This cannot vanish for distinct $a,b,c$ in an integral domain.

The first isolation formula is the full-rank probability. The second set has normalized additive energy $(3L-2)/L^2$ for $L=2^j$, since only repeated-point quadruples contribute. We prove the second limit and the empirical statement directly below. The general energy criterion appears in \cite{hash}. Except with probability at most $t2^{-n}$, there is no accidental valid slot and the dimension equals the stage. The stage weights imply $\Pr[j\le B]\le (B+2)/(t+2)+\negl(n)$ for every fixed $B$.

Encoding or projecting the offered witnesses preserves their number exactly and preserves positive verifiability. Thus Theorem~\ref{choice} gives the same sharp selection bound. For each integer $i\in\{0,\ldots,t\}$ certified by a predictor, offer all tags whose first $i$ bits are zero, requiring a validity certificate for the entire tag. If the predictor's output set is exactly $\{j\}$, only the rule for $i=j$ applies. Outside the accidental event the first $j$ coordinates are exactly the free positions. The resulting NP procedure therefore retains exactly one tag whenever the prediction succeeds on this event. This gives the upper bound. Always predicting zero gives the matching lower bound.
\end{proof}

\topic{Why the empirical law follows.}
For clarity, fix a set $A$ of $L=2^j$ points with no four distinct points summing to zero. For a uniform hash let $Z_x$ count competitors of $x$. In a factorial moment of fixed order $a$, a list of $a$ distinct nonzero differences from $A+x$ of rank $h$ contributes $L^{-h}$. Specify basis positions and the binary coefficients of the remaining vectors, at a cost depending only on $a$. Full rank contributes $1+O_a(1/L)$. At deficient rank some additional vector is the sum of at least two basis vectors. After dropping restrictions and fixing the others, the sum of two uniform points must lie in a given translate of $A$. Each nonzero sum occurs at most twice as an ordered pair, and zero occurs $L$ times, so this costs at most $3/L$. It follows that all fixed factorial moments tend to one uniformly in $x$.

For two independent uniform anchors and one common hash, the mixed factorial moments have the same count. The only additional case is a difference repeated across the two lists. For distinct anchors $x,x'$ the intersection of $A+x$ with $A+x'$ has size at most two, and the anchors coincide with probability $1/L$. The mixed moments thus also tend to one. Higher moments give uniform integrability and the Poisson law is moment determinate, giving two independent Poisson limits. Consequently the fraction of points with $a$ competitors has limiting variance zero and mean $\mathrm e^{-1}/a!$. Dividing this fraction by $a+1$ gives the fraction of buckets of size $a+1$. The fraction above size $B$ is at most $1/B$ by mean one. This proves the empirical assertion, including empty buckets.

The choice bound concerns a procedure given the observation alone. The hashing experiment is supplied the correct dimension. In fact a single positive proof can certify $j\ge i$ by exhibiting $i$ distinct double-valid pairs. Producing the exact dimension as the unique answer is what the last part rules out with high probability.

\subsection{Full preimages and the cost of isolating one}

Let $H_{n,t}$ be the deterministic map from the coins of the last experiment to its public observation. The stage, positions and preimages are private. Allocate fixed-length random fields for every possible choice, with unused bits ignored. For example use $n+O(\log(t+2))$ bits for dyadic stage rounding, $t$ fair position bits, and $2n$ bits per slot, using the first $n$ bits for a generated slot and the whole field for a uniform slot. The total input length is $\Theta(nt)$.

\begin{corollary}[An inversion characterization]\label{iso}
Assume $\Gen$. Then $H_{n,t}$ is an ordinary one-way function secure against polynomial-size circuits. Every randomized polynomial-size nondeterministic inverter, judged by exactly one distinct valid preimage, has success at most
\[
                                2/(t+2)+\negl(n).
\]
For each fixed $0<\varepsilon<1$ there is a family with $R$ input bits with success $O(R^{-1+\varepsilon})$. Conversely, existence of any efficient map on which all such inverters have persistent inverse-polynomial failure implies $\Gen$.
\end{corollary}
\begin{proof}
Filter the proposed preimages by evaluating the forward map. From each valid preimage produce its designated planted tag, using position zero in a double-generated pair. A singleton set of preimages gives a singleton tag. The reverse need not hold. Apply Theorem~\ref{choice}.

To see ordinary hardness, $J_n$ is one-way even against nonuniform circuits. An ordinary inverter's success can be checked deterministically, uniform inputs are in the image with probability at most $2^{-n}$, and ordinary tests admit complements. Given an inversion challenge for $J_n$, draw a layout for $H_{n,t}$. Choose a uniformly random generated position in the first pair, use the challenge there, and sample everything else honestly. Conditional on the layout the marked position is uniform among those generated positions even given the observation. Any valid inverse must plant a generated string in that pair. Unless a uniform slot was accidentally in range, the inverse contains a preimage at a genuinely generated position, so it contains one at the marked position with probability at least $1/2$ conditional on success. Thus success $s$ for $H$ gives success at least $(s-2^{-n})/2$ for $J_n$.

Take $t=n^d$ with $d$ a sufficiently large fixed integer. Since $R=\Theta(n^{d+1})$ this gives the claimed exponent. One can pad monotonically to $R=C_0 n^{d+1}$ for a fixed integer $C_0$ and fill intervening lengths with ignored seed bits. A valid inverse projects to a valid shorter inverse, and one distinct inverse projects to one. Polynomially related lengths preserve the bounds. Finally Theorem~\ref{posterior} proves the converse.
\end{proof}

\topic{Relation to planted block filters.} The PPT row of Theorem~\ref{choice} lets the adversary output a tag, and any one-way function suffices through a pseudorandom generator. The planted block filters of \cite{planted} instead certify surviving words with witnesses from inside each block. Their win event cannot be decided efficiently from the planted data, which is why that paper works with injective or regular one-way functions and Goldreich--Levin decoding.

This completes the proof of Theorem~\ref{main}. For comparison, no map can force negligible selection success in this model. On a nonempty preimage set choose a length uniformly from $1,\ldots,R+1$, then draw a pairwise independent affine hash of that output length and keep seeds hashing to zero. Some length puts the expected count in $[1/4,1/2]$. Pairwise independence yields singleton probability at least $\lambda-\lambda^2$ at that length, using the first two factorial moments. This is the Valiant--Vazirani bound $\Omega(1/R)$ \cite{vv}. The exact $2/(t+2)$ claim is for \emph{projected tags}. The full-preimage statement is an upper bound and leaves a gap to $1/R$.

\topic{Quantitative security.}
For a circuit super-bit of security $2^{n^\alpha}$ take the same construction without the uniform enumeration. At input length $R$ use seed parameter $n=\lceil(\log R)^b\rceil$ with $b\alpha>1$ and $t=\lfloor R/(C_0n)\rfloor$, padding as needed. The test sizes are polynomial in $R$ and the security and accidental-range errors are negligible in $R$. This gives full-preimage success $O((\log R)^b/R)$ for circuit families. Conversely the amplification from a weak comparison gap in Section~\ref{sec:gap} retains some stretched-exponential security if the gap holds against circuits of size $2^{n^\alpha}$. In Lemma~\ref{trim} use both test size and inverse tolerance $2^{n^{\alpha'}}$ for a fixed $0<\alpha'<\min(\alpha,1)$. The empirical threshold circuit still fits, Lemma~\ref{log} needs only a polynomial product for the entropy gain, and the final polynomial reindexing costs a further decrease in exponent.

\subsection{Isolation on sparse formulas with a planted assignment}\label{sec:prune}

Consider a sampler that produces a satisfiable formula $\Phi$ and one satisfying assignment $w$. Only $\Phi$ is shown to the isolator. On a random tape $r$ a verifier $V$ retains
\[
         \{u:\Phi(u)=1\ \text{and}\ \exists z\ V(\Phi,r,u,z)=1\}.
\]
We count distinct assignments $u$. The verifier can use many certificates $z$ for one assignment. An ordinary pruning procedure \cite{constant,obf} that outputs a subcircuit on the original variables is included by evaluating its output on $u$ and omitting $z$.

\begin{theorem}[Average-case isolation on sparse 3-CNF]\label{sparse}
Assume $\Gen$. For every fixed $0<\varepsilon<1$ there is a uniform polynomial-time sampler of pairs $(\Phi,w)$ on $R$ variables, for all sufficiently large $R$, with the following properties.
\begin{enumerate}
\item $\Phi$ is a 3-CNF with $O(R)$ clauses and a constant bound on the number of occurrences of each variable. The planted assignment $w$ satisfies $\Phi$.
\item Every randomized polynomial-size verifier as above retains exactly one satisfying assignment with probability at most $O(R^{-1+\varepsilon})$ over the sampler and its own tape.
\end{enumerate}
Conversely, persistent inverse-polynomial failure of all such verifiers for any sampler of satisfiable formulas with an assignment implies $\Gen$. For the forward implication the bound applies in particular to ordinary pruning with access to the entire formula.
\end{theorem}
\begin{proof}
Use $H_{n,t}$ with $t=n^d$. There is an absolute integer $A$ independent of $d$ such that for every fixed $d$ and each public observation $s$, the test
\[
                                H_{n,t}(u)=s
\]
has a uniformly constructible fan-in-two circuit of $O_d(tn^A)$ gates, counting input bits as well. Indeed, the fixed machine for $J_n$ has a polynomial-size uniform circuit. Use two copies per pair, multiplex the raw and generated slots, and compare the results to $s$. For pair $i$ the condition that its stage is at least $i$ is a comparison of the stage field to a precomputed cutoff. Choose a monotone rounding of the cumulative weights. Each comparison uses $O(n+\log(t+2))$ gates, and final conjunction is linear. The exponent in the bound on $J_n$ does not depend on $d$.

Replace large fan-out by trees of copy gates. The total number of wires was linear in the number of gates and inputs, so the size remains $O_d(tn^A)$. Give each wire value a variable, enforce the truth table of each gate by clauses of width at most three and require the output to be one. Every satisfying seed has exactly one extension by the gate values. Every satisfying assignment restricts to a valid seed. The bounded fan-out gives constant occurrence. Here 3-CNF allows clauses of smaller width.

Choose a constant integer $C_d$ bounding the variable count by $C_dn^{d+A}$. For target $R$ take $n=\lfloor(R/C_d)^{1/(d+A)}\rfloor$ and force any remaining variables to zero by unit clauses. Draw $u$ uniformly, compute $s=H_{n,t}(u)$ and output the formula for $s$ together with the unique satisfying extension of $u$. The public formula depends on $s$ and the length alone. Hence a successful verifier on formulas gives a successful inverter on $s$ by proposing a satisfying assignment with its proof and projecting to the seed. Corollary~\ref{iso} gives
\[
           O(n^{-d})=O_d(R^{-d/(d+A)}).
\]
Choose $d$ so that $d/(d+A)\ge1-\varepsilon$. Nonuniformity lets us fix a violating $R$ in the polynomial interval belonging to $n$ if necessary. For the converse apply Theorem~\ref{posterior} to $(\Phi,w)$ and check satisfaction on each proposed output.
\end{proof}

\topic{What the converse uses.}
The posterior procedure can guess auxiliary proofs for the acceptance of a proposed assignment. The converse for this model leaves open the implication to $\Gen$ from hardness for ordinary pruning alone. In that restricted model, persistent failure still implies ordinary one-way functions. Otherwise one can invert the map from sampler coins to the formula with high success infinitely often, recover an assignment from valid coins and output the circuit accepting just that assignment. The length padding and verification argument of Theorem~\ref{choice} applies here too.

This gives a conditional average-case analogue of the isolation question in \cite{constant,obf}. The distribution includes a private planted solution, and the assumption is one-sided pseudorandomness. Since the descriptions have length $O(R\log R)$ in a standard explicit encoding, choosing a smaller $\varepsilon$ absorbs this logarithmic cost as well.

\section{How many extra seed bits can range certification tolerate?}\label{sec:window}

The public-preimage experiment samples from a mixture. Here every test sees a \emph{uniform} string. Given a map $L_n:\bits^{s(n)}\to\bits^n$, let
\[
 C_L(y)=\ind_{\{y\notin\im L_n\}}.
\]
The orientation matters. The opposite answer always has a positive certificate. Assume $s$ is polynomially bounded and computable in polynomial time from $1^n$. The map is a uniform family evaluated with parameter $1^n$.

\begin{theorem}[The logarithmic window]\label{th:window}
The following statements hold for uniform inputs and nonuniform NP tests.
\begin{enumerate}
\item If $n-s(n)=\omega(\log n)$, every $C_L$ has a constant test of negligible error.
\item If $|s(n)-n|=O(\log n)$, $\Gen$ is equivalent to persistent inverse-polynomial hardness of some $C_L$. For $s(n)\ge n$, one fixed family gives error at least $n^{-\eta}$ for every fixed $\eta>0$ at all sufficiently large lengths under $\Gen$.
\item For each $s(n)-n=\omega(\log n)$ there exists an oracle relative to which no ordinary uniform one-way function exists, yet some $C_L$ has success at most $1/2+\negl(n)$ against every polynomial-size NP test. Every nonzero range element has a unique certificate of membership after ignoring unused seed bits.
\end{enumerate}
\end{theorem}

The last assertion limits relativizing converses. It does not establish an unrelativized separation. The range of the oracle map is in unambiguous polynomial time, with a separate deterministic acceptance rule for zero. This makes the obstruction independent of high ambiguity on the ordinary rows.

\subsection{From uniform error to regret}

The constant one test has error at most $2^{s-n}$, proving the first part. For the converse in the second, put $p=2^{-1-\max\{s-n,0\}}$. With a fresh symbol $\star$ outside the output alphabet consider
\[
 P=pU_n+(1-p)\delta_\star,\qquad Q=L_n(U_s).
\]
On each $n$-bit string the sign of $P-Q$ is positive precisely outside the range. Inside, $Q(y)\ge 2^{-s}\ge2p2^{-n}$. Thus for every test $T$,
\[
 d(P,Q)-\Adv_T(P,Q)\ \ge\
 p\Pr_{y\gets U_n}[T(y)\ne C_L(y)] .
\]
The contribution of $\star$ to the regret is nonnegative. A common tag gives fixed-length encodings. If the seed surplus is $O(\log n)$, a persistent inverse-polynomial error forces $\Gen$ by Theorem~\ref{main}.

\subsection{Spreading the hard instances over the uniform cube}

For completeness we give the other implication directly. We adapt the two hashes used to study short descriptions in the companion work \cite{short}. Here a second-moment bound suffices. Use the fixed map $J_k$ of Lemma~\ref{univ}. Write $Y=J_k(U_k)$, $d=\lceil\log(k+1)\rceil$, $\ell=d+4$. Choose independent uniform binary affine maps
\[
 A:\bits^k\to\bits^k,\qquad H:\bits^{2k}\to\bits^{k+\ell}.
\]
Let $R$ be their full description of fixed length $r$. Consider the map
\[
 (R,j,u,p')\ \longmapsto\
 (R,[H(J_k(A(u0^{k-j})))]_{j+\ell},p'),
 \qquad |j|_{\rm enc}=d,\quad |u|=j,\quad |p'|=k-j .
\]
A code for $j>k$ goes to a fixed zero output. The two variable fields on the right have combined length $k+\ell$, and $j$ is hidden. Call the output length $b=r+k+\ell$. The seed has $b-4$ bits, so at least $15/16$ of the cube lies outside the range.

\begin{lemma}\label{lem:spread}
Under $\Gen$, every polynomial-size NP test for the complement of this range makes error $\Omega(1/k)$ on $U_b$, persistently.
\end{lemma}
\begin{proof}
It suffices to consider a test $T$ of error less than $.01$. Its uniform acceptance is at least $.92$. For $0\le j\le k$ define
\[
 f_j(y)=\Pr_{R,p'}[T(R,[H(y)]_{j+\ell},p')=1]
\]
with $p'$ uniform of length $k-j$. For uniform $y$, the probability that some $f_j(y)<.85$ is negligible. Indeed if the bad set for one $j$ has density $\beta>0$, use its uniform law as input to $H$. The joint law of $R$ and the hashed prefix is within
$\frac12\sqrt{2^{j+\ell-2k}/\beta}$ of uniform by pairwise independence and Cauchy--Schwarz. The acceptance gap is at least $.07$, so $\beta=O(2^{\ell-k})$. Sum over $j$.

There is a randomized NP test accepting when the empirical estimates of \emph{all} $f_j$ exceed $.825$. Each comparison is a positive threshold and the conjunction uses a list of proofs. With $O(k)$ independent trials per index the probability of any estimation error exceeding $.02$ is exponentially small. The order $U_{2k}\preN Y$ therefore implies
\[
 \Pr_{y\sim Y}[\min_j f_j(y)\ge .80]\ge 1-\negl(k).
\]

For a supported $y$, let $j(y)=\lceil-\log Y(y)\rceil\in[0,k]$. At this scale the expected number of $u$ for which $J_k(A(u0^{k-j}))=y$ is $2^jY(y)\ge1$. Pairwise independence and the second moment bound give probability at least $1/2$ of a hit. Draw $y\sim Y$ and form the view
$V=(R,[H(y)]_{j(y)+\ell},p')$ with fresh $R,p'$. For a good $y$, a union bound gives joint probability of a hit and acceptance at least $0.50+0.80-1=0.30$. Both events use $A$, and no independence between them is needed. Thus the view lands in the range and is accepted with probability at least $0.29$ for large $k$.

Finally write $U=U_b$. In two independent views, condition on the same $R$. Distinct $y,y'$ give independent uniform hashed prefixes over $H$, even across different lengths. Their independent pads complete two uniform strings. Equal $y$ use the same prefix, increasing the collision ratio by a factor $2^{j(y)+\ell}$. Hence
\[
 \E_U[(V/U)^2]
 =1+\sum_{y:Y(y)>0}Y(y)^2(2^{j(y)+\ell}-1)
 \le 1+2^{\ell+1}.
\]
Cauchy--Schwarz on the event of acceptance inside the range gives uniform error at least $0.29^2/(1+2^{\ell+1})$.
\end{proof}

One map handles all exponents. Put $t=\max\{0,n-s(n)\}$. Use a self-delimiting field $0^a1$ on the seed for $3\le a\le\lfloor\log n\rfloor$ and copy it to the output immediately after a fixed $0^t$ tag. On branch $a$ use $k=\lfloor n^{1/a}\rfloor$ and the preceding map, copying $n-t-a-1-b$ further seed bits into the remaining positions. This uses $n-t-4\le s(n)$ bits. Ignore surplus bits. Invalid or oversized branches output $0^n$, which occurs on no valid tagged branch. The variable root can be computed by integer arithmetic, and every fixed branch fits eventually since $b=O(k^2)$. 

Condition on the uniform input having prefix $0^t0^a1$. The copied positions are independent and fixing them gives a test for Lemma~\ref{lem:spread}. The disjoint tags ensure that no other branch adds range elements there. For each fixed $a$ the uniform error is thus $\Omega(2^{-t-a-1}/k)$. Polynomial size in $n$ is polynomial in $k$, and nonuniformity allows a violating length to be fixed in any padding interval. This proves part 2. When $s(n)\ge n$, take any fixed $a>1/\eta$ with $a\ge3$ to get the asserted lower bound with the same map.

\subsection{An oracle above the window}

We give the proof of part 3. Oracle constructions separating average-case hardness from one-wayness go back to work discussed by Wee \cite{wee}. The issue here is hardness against nondeterministic circuits on uniform strings, with a prescribed number of seed bits. Our construction uses sparse rows, as in the worst-case oracle argument of \cite{conp}, and an average-case bound that allows the accepting proofs to inspect other rows.

Set $h(n)=\min\{n,\max\{0,s(n)-n\}\}$. For every length $n$ and every $z\in\bits^n$ choose independently a fair bit $b_z$ and a uniform $h(n)$-bit key $k_z$. The first component of the Boolean oracle is
\[
 A(z,k)=\ind_{\{b_z=1,\ k=k_z\}}.
\]
The map $L_n(z,k,\mathrm{pad})$ outputs $z$ if $A(z,k)=1$ and $0^n$ otherwise, ignoring all remaining bits. This parsing applies at all large lengths. Use a constant map at exceptional small lengths. Apart from the single input $0^n$, the desired answer on $z$ is $1-b_z$.

\topic{The second component.}
We add a prefix-existence oracle $B$. A query encodes a deterministic oracle machine $M$, a clock $S\ge2$, an input length $l\le S$, a target $y$ and a prefix $v$. Require a canonical encoding with at least $(S+2)^4$ padding bits and all fields of length at most $S$ apart from padding. The answer tells whether there is an $l$-bit input extending $v$ on which $M$ outputs $y$ within $S$ steps in the following simulation.
\begin{itemize}
\item Direct queries to $A$ are answered truthfully only at row lengths $m$ satisfying $h(m)\le32\log S$. Return zero at all larger key lengths.
\item Queries to $B$ receive their actual answers, defined recursively. Malformed requests receive zero.
\end{itemize}
Machines pay for writing each query on a blank tape. Padding forces strictly smaller clocks at recursive calls, so the definition is well founded. By induction the answer at clock $S$ depends only on rows with $h(m)\le32\log S$. The description uses a fixed polynomial-length encoding for all legitimate queries.

\topic{Every uniform evaluator can be inverted.}
Fix an evaluator and choose a polynomial clock $S=S(l)\ge l+2$ covering its computation on length $l$, including the length parameter, with its description and output fitting the fields. In the truncated simulation above call the map $\widetilde M$. For uniform $x$ let $x'$ be the lexicographically first preimage of $\widetilde M(x)$ under $\widetilde M$. Given this target, the prefix oracle recovers $x'$ by a polynomial number of queries.

Condition on the visible rows and on $x$. Both truncated runs on $x,x'$ are fixed independently of all hidden rows. Each of the two runs makes at most $S$ hidden probes. The probability of a nonzero answer at any fixed such probe is at most $S^{-32}$. A union bound over both runs gives
\[
 \Pr[\text{some hidden probe hits}]\le 2\cdot S\cdot S^{-32}=2S^{-31}.
\]
Without a hit the true computations agree with the simulated ones up to every step. The inverter therefore succeeds on the \emph{true} image except with probability at most $2S^{-31}$ over the oracle and $x$. By Markov's inequality and Borel--Cantelli, almost surely its failure fraction is at most $l^{-10}$ for all large $l$. Take a countable intersection over evaluators and clocks. This rules out ordinary uniform one-way functions. It also rules out $\Gen$ directly, since an inverter with verification distinguishes generated outputs from uniform by testing inversion failure.

\begin{lemma}[Average-case bound for sparse rows]\label{lem:rows}
With probability one, for all large $n$, every nondeterministic oracle circuit of size at most $S=\lfloor 2^{h(n)/40}\rfloor$ predicts $1-b_z$ on a uniform row with probability at most $1/2+2^{-h(n)/4}$. Size includes query wires and witness length.
\end{lemma}
\begin{proof}
Abbreviate $h=h(n)$, $M=2^n$, $Q=2^h$, $\delta=2^{-h/4}$. Fix the other lengths of $A$ and a circuit. All accessible $B$ answers are independent of this row array, since their clocks are at most $S$ and $32\log S<h$. After fixing a witness, an accepting computation inspects at most $S$ rows of this length.

Write $Z_0,Z_1$ for the numbers of accepted rows with bit zero and one respectively. Except with probability $\exp(-\Omega(\delta^2 M))$ there are at most $(1/2+\delta/4)M$ one rows. Success exceeding $1/2+\delta$ then implies
\[
 Z_0-Z_1>3\delta M/4 .
\]
For each accepted zero row fix one accepting witness. Draw an independent uniform subset $J$ of $K=\lfloor\delta M/(16S)\rfloor$ rows. Count an accepted zero row in $J$ only if its chosen computation queries no other row of $J$. Conditional on its inclusion, the probability of a conflict is at most $S(K-1)/(M-1)\le\delta/16$. Subtract from this count \emph{all} accepted one rows in $J$, and call the difference $D_J$. Its conditional mean on the given array is at least $11\delta K/16$. Since $D_J\le K$, it exceeds $\delta K/2$ with probability at least $3\delta/16$.

Now fix $J$ and all rows outside it, leaving the rows in $J$ independent. Mark $z\in J$ if there exists an accepting witness when its row is blank, with no query to any other row of $J$. Choose one such witness by a fixed rule, and write $P_z$ for the at most $S$ keys it probes on row $z$. These choices depend only on the fixed data. Every counted zero row is marked, regardless of the earlier witness choice. For a marked one row with $k_z\notin P_z$, the new witness still accepts. Consequently
\[
 D_J\le\sum_{z\ \mathrm{marked}}
 \left(\ind_{\{b_z=0\}}-\ind_{\{b_z=1,\ k_z\notin P_z\}}\right).
\]
The summands are independent, in $[-1,1]$, with means at most $S/(2Q)=o(\delta)$. Hoeffding bounds the probability that this sum exceeds $\delta K/2$ by $\exp(-\Omega(\delta^2K))$. Combining the two orders of exposure bounds the violation probability for the fixed circuit by
\[
 \exp(-\Omega(\delta^2 M)) + O(\delta^{-1})\exp(-\Omega(\delta^3 M/S)).
\]
Since $h\le n$, the second exponent in magnitude is at least a constant times $2^{9n/40}$, while $\log$ of the circuit count is $O(S\log S)$ under the wire convention. The union bound is summable. Borel--Cantelli proves the lemma.
\end{proof}

Here $h=\omega(\log n)$, so $S$ eventually exceeds every polynomial and $\delta+2^{-n}$ is negligible. The last summand accounts for $0^n$. Intersect the probability-one events of the lemma and the inversion argument and fix the oracle. This completes Theorem~\ref{th:window}.

\section{How weak a generator suffices?}\label{sec:weak}

There is a second, direct route to the entropy gain which uses the unused output strings of a stretching map. It gives an exact density threshold and clarifies why merely hitting an accepting set does not finish the construction.

\begin{theorem}[A single density]\label{balanced}
$\Gen$ holds if and only if there are an efficient $g:\bits^n\to\bits^{n+1}$ and a fixed inverse polynomial $\gamma>0$ with the following property. At all sufficiently large $n$ for each polynomial size bound, every NP test accepting exactly half the strings accepts at least a $\gamma$ fraction of the generated seeds. More generally the sufficient condition for $m>n$ output bits uses tests accepting exactly $2^m-2^n$ strings.
\end{theorem}
\begin{proof}
The forward direction follows by comparison with uniform, taking $\gamma=1/4$. For the other direction set $Y=g(U_n)$ and $N=2^n$. Consider any empirical average $V$ of polynomially many NP tests. Sort the output strings by score and break ties lexicographically. Membership in the top $2^m-N$ strings is an NP test. Hardwire the cutoff score and boundary string and use a positive threshold on the number of accepting tests, with the necessary lexicographic comparison in the tie case.

At least $\gamma N$ seeds form the set $W$ whose images land in this upper part. At most $N-|W|$ strings in the bottom $N$ can already have preimages. Assign to every $u\in W$ a distinct unused bottom string $j(u)$. This assignment is for the proof only. Define $D_V$ by drawing $u$ uniformly and returning $g(u)$, except that on $W$ a fair coin replaces it by $j(u)$. Then
\[
           \E_{D_V}V\le\E_Y V,\qquad H(D_V)\ge H(Y)+\gamma.
\]
Indeed the original $g(u)$ is a function of the new output, as $j$ is injective into unused strings. The conditional entropy of the new output given $g(u)$ is at least its conditional entropy given $u$, which is $|W|/N$.

For a fixed polynomial test budget and tolerance $\tau=n^{-j}$ the set of all laws of entropy at least $H(Y)+\gamma$ is convex and compact. If no such law has advantage at most $\tau$ over $Y$ for all tests, minimax gives a mixture defeating every law in this set by more than $\tau$. Approximate it uniformly within $\tau/4$ by an empirical average as in Lemma~\ref{trim}. The preceding reassignment contradicts the separation. Diagonalize in the budget and $j$ as before. Lemma~\ref{extract} applies to the resulting high entropy law, even though the assignments and the law need not be computable.
\end{proof}

The density $1/2$ for one-bit stretch has a simple interpretation. For an injection, an exactly balanced test accepting a $\theta$ fraction of generated seeds differs from the complement of the range on precisely a $\theta$ fraction of all strings. At any larger density $1/2+\sigma$, every injection already forces generated acceptance at least $2\sigma$ by cardinality alone. In the other direction Theorem~\ref{balanced} allows arbitrary collisions. The rare-seed construction of \cite{five} explains why a single hit in every dense set is a genuinely weaker premise.

\subsection{The optimal entropy gain from a balanced test}\label{sec:sharpentropy}

There is a precise quantitative form of the one-bit implication. Keep the uniform evaluator $g$, put $N=2^n$ and let $Y=g(U_n)$ on $2N$ strings. Suppose every exactly balanced NP test hits at least a $\gamma$ fraction of generated seeds, with the same size and length quantifiers as in Theorem~\ref{balanced}. We treat fixed $0<\gamma<1/2$ and inverse-polynomial targets tending to zero.

\topic{The endpoint is a limit.}
In fact some balanced affine test accepts at most
$\tfrac12-\tfrac1{2\sqrt{2N-1}}$ of the generated seeds. Put
$\theta_v=\E_{y\sim Y}(-1)^{v\cdot y}$. Orthogonality and the support bound give
\[
 \sum_{v\ne0}\theta_v^2=2N\sum_y Y(y)^2-1\ge 1 .
\]
Choose a nonzero $v$ of largest absolute bias and accept the less likely parity. This test has linear size and can hardwire $v$. Thus no generator meets the exact premise at $\gamma=1/2$.

\begin{theorem}\label{th:entropycurve}
Under this assumption there exists a law $D\preN Y$ with
\[
 H(D)-H(Y)\ \ge\ -\log(1-\gamma)-\negl(n).
\]
When $g$ is injective one can also ensure $\sum_x D(x)^2\le (1-\gamma+\negl(n))/N$. These gains are sharp for relativizing arguments, up to negligible slack.
\end{theorem}

\begin{proof}
Fix a polynomial test budget and an inverse-polynomial tolerance $0<\tau<\gamma$. Consider an empirical average $V$ of polynomially many NP tests and order the points by decreasing score, breaking ties lexicographically. A prefix has a positive certificate by the argument of Theorem~\ref{balanced}. Let $k_i$ be the number of preimages at rank $i$, put $K_j=\sum_{i\le j}k_i$ with $K_0=0$, and let $B$ be the lower convex envelope of the points $(j,K_j)$. Its successive slopes $b_i=B(i)-B(i-1)$ are nonnegative and nondecreasing. On each linear segment they equal the corresponding block average of the $k_i$.

\topic{Why the midpoint survives convexification.}
We claim $B(N)\ge g_0 N$ for $g_0=\gamma-\tau$. Otherwise the two endpoints of a segment covering $N$ give a mixture of two prefixes with expected size $N$ and expected generated acceptance less than $g_0$. Round the mixing probability toward the larger prefix by at most $\tau/32$ to a dyadic value. For each point choose the prefix using a pairwise independent affine hash of that point. Independently, accept additional points using a second such hash with probability in $[\tau/16,\tau/8]$. Each fixed choice of hashes is an NP test. Its expected number of rejected points is at most $(1-\tau/16)N$, with variance at most $N$. With probability $1-O(1/(N\tau^2))$ it accepts at least $N$ points. The expected generated acceptance is below $\gamma-3\tau/4$. Thus some fixing accepts at least $N$ points with generated acceptance below $\gamma$, since otherwise the expectation is at least $\gamma(1-O(1/(N\tau^2)))$. Intersect with a lexicographic initial segment to leave exactly $N$ points. This contradicts the hypothesis. The argument needs no concentration under $Y$.

\topic{An entropy calculation using integer multiplicities.}
Set $D_V(i)=b_i/N$. The cumulative masses satisfy $B(j)\le K_j$, so summation by parts gives $\E_{D_V}V\le \E_Y V$. Let $w=b_N$. Since $\sum_{i\le N} b_i=\sum_{i>N}(1-b_i)=B(N)$, we have $g_0\le w\le1-g_0$. Define $\phi(b)=-b\log b$ for $0\le b\le1$ and zero for $b>1$, with $\phi(0)=0$. Then
\[
 N(H(D_V)-H(Y))=\sum_i(k_i\log k_i-b_i\log b_i)
 \ge \sum_i\phi(b_i).
\]
On blocks with slope at most one use $k_i\log k_i\ge0$ for integer counts. On the other blocks use convexity. On the first $N$ ranks use $\phi(b)\ge-b\log w$. On the last $N$ use $\phi(b)\ge(-w\log w)(1-b)/(1-w)$, valid even above one. Summation gives a gain of at least
\[
 g_0\,\frac{-\log w}{1-w}\ge-\log(1-g_0),
\]
since $(-\log w)/(1-w)$ decreases. For an injection every $b_i\le1$, and summing $b(1-b)\ge(1-w)b$ on the first half and $b(1-b)\ge w(1-b)$ on the second gives $\sum b_i^2\le N(1-g_0)$.

The constraints on entropy and squared mass define a convex compact set. Apply the empirical minimax argument in Theorem~\ref{balanced} to that set, and diagonalize with $\tau$ and the comparison tolerance tending to zero faster than any inverse polynomial. This proves both assertions on a single law.
\end{proof}

\topic{Matching example relative to an oracle.}
We build an example satisfying the balanced-test hypothesis at $\gamma$ itself. Put
\[
 a=2^{-\lceil n/10\rceil},\qquad
 L=\left\lceil\frac{N}{1-\gamma-a}\right\rceil,\qquad
 \epsilon=a/2 .
\]
For either type of target, $L\le2N$ eventually. Ignore exceptional small lengths. Let $\Omega$ be the initial interval of $L$ output strings. Independently at each length let the oracle $g$ be a uniform injection into $\Omega$. Write $U_\Omega$ for the uniform law on $\Omega$. We show that almost surely, for each polynomial size bound and all sufficiently large lengths, every NP oracle circuit $T$ within the bound satisfies
\[
                \Pr[T(U_\Omega)=1]-\Pr[T(Y)=1]\le\epsilon .
\]

Fix a circuit and all other oracle lengths. If the displayed inequality fails, its acceptance on the holes $\Omega\setminus\im g$ exceeds that on images by more than $\epsilon$. Hide a uniform set of $k=\lfloor\sqrt N\rfloor$ seed entries. For each output let $A$ indicate the existence of an accepting computation avoiding these entries. This indicator depends only on the revealed table and is bounded by true acceptance. For every accepted hole one fixed proof touches a hidden entry with probability at most $qk/N$ for a circuit making $q$ queries. By Markov's inequality the probability of losing more than an $\epsilon/4$ fraction of all holes is at most $4qk/(N\epsilon)=o(1)$. By sampling without replacement, the true acceptance fraction on the hidden images exceeds that on all images by more than $\epsilon/4$ with probability $o(1)$, since $k\epsilon^2=2^{\Omega(n)}$. Thus a violating table yields, with probability at least $1/2$, a gap of $\epsilon/2$ for $A$ between the holes and the hidden images.

Condition instead on the hidden seed indices and the revealed entries. The hidden images are a uniform $k$-subset of the remaining population, and the holes form the rest. Since $L-N\ge k$ eventually, a gap of $\epsilon/2$ forces a deviation of at least $\epsilon/4$ in the sample mean from the population mean. The sampling-without-replacement tail is $\exp(-\Omega(k\epsilon^2))$. Even after multiplying by two and summing over all circuits of any fixed polynomial size, the bound is summable in $n$. Borel--Cantelli and a countable intersection prove the claim. One may encode the oracle bitwise since revealing a full entry only strengthens the circuit.

Every balanced test accepts at least $L-N$ points of $\Omega$, so its generated acceptance is at least
\[
                1-N/L-\epsilon\ \ge\ \gamma+a-\epsilon\ \ge\ \gamma .
\]
A deterministic circuit can hardwire the endpoint of $\Omega$ and test its complement. Hence any $D\preN Y$ has negligible mass $\lambda$ outside $\Omega$. Splitting on membership in $\Omega$ gives
$H(D)\le\log L+h_2(\lambda)+\lambda(n+1)$, where $h_2$ is binary entropy. Cauchy--Schwarz gives $\sum_x D(x)^2\ge(1-\lambda)^2/L$. Since $H(Y)=\log N$ and $N/L=1-\gamma+O(a+1/N)$, both bounds match Theorem~\ref{th:entropycurve} up to negligible error.

\section{The oracle barrier for constant error}\label{sec:barrier}

We prove Theorem~\ref{head:B}. A known scale gives a length-preserving map by two hashes. We then build a single oracle where every sufficiently large generator length has such a scale, yet all maps with the prescribed advice budget admit accurate tests along subsequences. We use the colored occupancy method of \cite{iso}. We give the full argument, including its extension from singleton seeds to image points of arbitrary multiplicity.

\subsection{What the scale buys}\label{sec:bandproof}

Suppose $Y=G_m(U_m)$ on $3m$ bits satisfies $U_{3m}\preN Y$ and
\[
   C=\{y:2^{-j-1}\le Y(y)\le 2^{-j}\},\qquad Y(C)=c\ge 1/100 .
\]
Given $j$, put $\theta=\min(m,j+1)$ and $\lambda=\theta+4$. Choose independent uniform binary affine maps $A:\bits^m\to\bits^m$ and $H:\bits^{3m}\to\bits^{m+4}$ and write $R$ for their descriptions. Use
\begin{equation}\label{eq:knownscale}
 (R,u,p,d')\longmapsto\big(R,[H(G_m(A(u0^{m-\theta})))]_{\lambda},p\big),
 \quad |u|=\theta,\quad |p|=m-\theta,\quad |d'|=4 .
\end{equation}
The four bits $d'$ are ignored. Both lengths are $B(m)=4m^2+15m+8$ independently of $j$. The range has density at most $1/16$.

Suppose an NP test $T$ has uniform error below $.01$. Its uniform acceptance exceeds $.92$. For each $y$ let $f(y)$ be its acceptance probability on $(R,[H(y)]_\lambda,p)$ for fresh uniform $R,p$. As in Lemma~\ref{lem:spread}, if the uniform density of $\{y:f(y)<.85\}$ is $\beta>0$, hashing the uniform law on that set gives
\[
                .07\le \tfrac12\sqrt{2^{\lambda-3m}/\beta}.
\]
Thus $\beta$ is exponentially small. An empirical threshold at $.825$ in $O(m)$ trials gives
$\Pr_{y\sim Y}[f(y)<.80]\le\negl(m)$. Indeed, for each fixed list of trials one can hardwire the list and $j$ and guess proofs for the requisite number of distinct trials. Apply the comparison to each such circuit and average over the lists. The two tails follow by concentration.

On $C$ one has $1\le 2^\theta Y(y)\le2$, using the granularity of $Y$ if $\theta=m$. The $2^\theta$ trials through $A$ are pairwise independent, and hit a preimage of $y$ with probability at least $1/2$ by the second moment bound. Draw $y$ from $q=Y\mid C$ and let $V=(R,[H(y)]_\lambda,p)$. By the union bound the view is in the range and accepted with probability at least $.29$ for large $m$. With $U$ uniform on the output cube, distinct labels have independent hashed prefixes, giving
\[
 \E_U[(V/U)^2]=1+(2^\lambda-1)\sum_y q(y)^2\le 1+32/c.
\]
Cauchy--Schwarz gives error at least $.29^2/(1+32/c)>10^{-5}$. At length $N$ take the largest $m$ with $B(m)\le N$ and copy the remaining bits. A violating test fixes a suffix with no larger error. Since $m=\Theta(\sqrt N)$, this preserves polynomial size and needs only $\lceil\log(m+1)\rceil$ bits of advice. A computable scale eliminates the advice. For a computable list of bounded size, copy a branch tag and condition on a correct branch, losing only a constant factor.

\subsection{The block for one machine}\label{sec:oblock}

Fix an integer allowance $a(N)=o(\log N)$, possibly uncomputable. Fix a deterministic oracle machine with a polynomial clock, truncated to return $N$ bits. For a large integer $t$ put
\[
 \begin{gathered}
 N=2^{t^2},\qquad v=\max\{t,4(a(N)+1)\},\qquad b=2^v,\qquad
 Q=N^d,\qquad I=[b,Q]\cap\N,\\
 s=v^4,\qquad L=2^s,\qquad S=2^{v^3},\qquad
 K=2^{\lfloor s/8\rfloor},\qquad \delta=1/K .
 \end{gathered}
\]
The fixed integer $d\ge2$ bounds the machine's running time by $Q$. For this stage $v=o(t^2)$, $\log S=o(s)$ and $s=o(b)$. We take $t$ large enough that $Q\le S$. For each advice string $h$ of length at most $a(N)$ let $P_h$ denote the resulting map on $N$ bits. There are fewer than $2^{v/4}$ tags. In estimates for one tag we suppress $h$.

The forward part of the Boolean oracle stores tables $f_m:\bits^m\to\bits^{3m}$ by a bit encoding of length at least $m$ and polynomial in $m$. We may expose a full reply on the first query at an address. Only lengths in $I$ are varied here. All accessible data outside the block, apart from its own helper, can be fixed independently of this block, as verified in Section~\ref{sec:ostages}. The helper is too long for $P_h$ to query.

\topic{Colors and palettes.}
Let $R$ be the least power of two at least $Q^2 b$. Independently give each address at length $m\in I$ a uniform color from $R$ colors reserved for $m$. There are $D=R|I|$ colors. Each color $c$ at length $m$ has a palette $\mathcal Y_c$ of size $M_c$, a power of two with
\[
                 2^{\lfloor m/3\rfloor}\le M_c\le 2^{\lfloor2m/3\rfloor}.
\]
We choose the sizes in Section~\ref{sec:owalk}. Given them, take disjoint uniform palettes among the nonzero $3m$-bit strings at each length, independently between lengths. These fit since $\log R=o(b)$. Independently at each address of $c$, return the blank $0^{3m}$ with probability $\delta$, and otherwise a uniform element of $\mathcal Y_c$. The colors, palettes and marks below are private to the construction.

Call a path of $P_h$ \emph{kept} if its distinct forward addresses in $I$ have distinct colors and all return nonblank values. Repeated reads of one address are allowed. The expected fraction of discarded seeds is at most $Q^2/(2R)+Q\delta$. Conditional on the palettes, the color and blank status at each fresh address are still unexposed, even along an adaptive computation.

For a color $c$, output $z$ and nonzero candidate label $y$ of the correct length define $A_c(z,y)$ to be the set of addresses $x$ of color $c$ for which a kept computation outputs $z$ and visits $x$ when the reply at $x$ is forced to $y$ on every visit. This includes an address that is actually blank. With the coloring and the other colors' replies fixed, the set is invariant under all changes of replies within $c$, since a kept path visits at most one distinct address there. A realized kept path through $c$ outputs $z$ exactly when some nonblank $x$ of that color belongs to $A_c(z,f_m(x))$.

\topic{Positive certificates with two supporting paths.}
Independently mark every $(h,z,c,y,x)$ with probability $L^2/M_c$, including candidate labels outside the palette. Call $(c,y)$ marked for $(h,z)$ if $A_c(z,y)$ contains a marked address. Conditional on the actual table, a set larger than $M_c/L$ misses all marks with probability at most $e^{-L}$. There are at most $D2^{N+3Q+v/4}$ choices of $(h,z,c,y)$, so with probability $1-o(1)$ every such large set in the actual table is marked.

Set $H(h,z)=1$ if no kept seed outputs $z$, or if some realized kept path producing $z$ uses a pair marked for $(h,z)$. In the latter case a realized path and a second, possibly hypothetical, path witnessing a single marked address suffice. Choose independent uniform $4Q$-bit tokens $\tau_{h,z}$. The only public helper bits of this stage are
\begin{equation}\label{eq:oswitch}
        O_{\rm help}(N,h,z,u)=\ind\{u=\tau_{h,z}\}\,H(h,z).
\end{equation}
Guessing $u$ gives an NP test accepting precisely when $H(h,z)=1$. Every nonmember is accepted. The next step bounds its false positives.

\subsection{From occupancy to error}\label{sec:opot}

At a fixed vector of palette sizes and tag $h$, call a kept path to $z$ \emph{large at $c$} if it uses a label $y$ of $c$ with $|A_c(z,y)|>M_c/L^3$. Let $e_c$ be the expected uniform mass of $z$ having at most $b$ kept preimages and at least one such path. Then
\begin{equation}\label{eq:oerr}
 \E\Pr_{U_N}[H(h,z)\ne\ind\{z\notin\im P_h\}]
 \le Q^2/(2R)+Q\delta+1/b+Q/L+\sum_c e_c .
\end{equation}
Indeed, outputs having only discarded preimages cost at most the discarded seed mass, and those having more than $b$ kept preimages cost at most $1/b$. On any realized path the chance of marking any one pair below the large-set threshold is at most $1/L$ by a union bound. Charging over all $2^N$ seeds and their at most $Q$ queries gives $Q/L$. Both charges use length preservation.

For analysis only, retain each seed independently with probability $p=1/b$. Let $V$ be the expected fraction of outputs occupied by at least one retained kept seed, so $0\le V\le p$. A color is eligible if its size can be divided by $L^6$ within the allowed range. Write $V'_c$ for the potential with that size changed.

\begin{lemma}[One change of scale]\label{lem:opot}
For every eligible color $c$ and an absolute constant $C$,
\[
                  (p/4)e_c\le V-V'_c+C/L .
\]
\end{lemma}
\begin{proof}
Condition on the coloring, all palettes, the other colors' assignments and the retained seeds. Write $M=M_c$ and $M'=M/L^6$. To shrink $c$, take a uniform $M'$-subset of its palette and redraw all its assignments with the same blank probability. Marginalizing over the old palette gives the required smaller experiment.

Fix $z$. If a retained kept path to $z$ avoids $c$, both occupancy probabilities are one. In that case, if there is just one retained kept path, it avoids $c$. Otherwise let $B_x$ consist of the labels $y\in\mathcal Y_c$ with $x\in A_c(z,y)$ witnessed by a retained seed. Let $B_x^+$ use all seeds. Put
\[
 q_z=M^{-1}\sum_x |B_x^+|,\qquad
 J_z=\{y\in\mathcal Y_c:|A_c(z,y)|>M/L^3\}.
\]
Here $x$ ranges over addresses of $c$. Double counting gives $|J_z|\le L^3 q_z$. Also the uniform average of $\E q_z$ is at most $1/(1-\delta)$. In fact $(1-\delta)q_z$ is the conditional expected number of distinct successful addresses at $z$. Each realized kept seed accounts for at most one such address for this color, and the two cubes have equal size.

Let $u_x=(1-\delta)|B_x|/M$ and $t_x=(1-\delta)|B_x\setminus J_z|/M$. Independence of assignments gives
\[
       \prod_x(1-t_x)-\prod_x(1-u_x)
\]
as the probability of occupancy exclusively through labels in $J_z$. This upper bounds the probability of a sole retained kept path large at $c$.

The smaller palette meets $J_z$ with probability at most $q_z/L^3$. Ignoring these labels, let $X_x$ be $1-\delta$ times the fraction of the smaller palette in $B_x\setminus J_z$. Sampling without replacement gives $\E X_x=t_x$ and $\Var X_x\le t_x/M'$. Even though the $X_x$ can be correlated,
\begin{equation}\label{eq:oprod}
             \E\prod_x(1-X_x)\ge\prod_x(1-t_x)-O(1/L).
\end{equation}
If $\sum_x t_x>2\ln L$, the right product is at most $L^{-2}$. Otherwise, on indices with $t_x\ge L^{-2}$, telescoping and replacing $X_x$ by its mean costs at most $\sum\sqrt{t_x/M'}\le 2L\ln L/\sqrt{M'}$. On the remaining indices, telescoping $0\le e^{-w}-(1-w)\le w^2/2$ gives
\[
      \prod_x(1-X_x)\ge\exp\big(-\textstyle\sum_x X_x\big)-\tfrac12\sum_x X_x^2
\]
for their subproduct. Jensen bounds the expected exponential below by the corresponding product of $1-t_x$. The squares cost at most $(\ln L)(L^{-2}+1/M')$. As $M'\ge2^{\lfloor b/3\rfloor}$, this proves \eqref{eq:oprod}.

Restoring the ignored labels costs at most $q_z/L^3$ in the smaller experiment's expected emptiness. Subtracting the old emptiness probability shows that the sole-path probability is at most the occupancy drop plus $O(1/L)+q_z/L^3$. Average this inequality. At an output counted by $e_c$, designate one large path \emph{before} thinning. It survives alone with probability at least $p(1-p)^{b-1}\ge p/4$. Largeness uses all seeds, so the designation is independent of thinning.
\end{proof}

\subsection{Selecting the sizes while preserving a band}\label{sec:owalk}

We need the occupancy drops to telescope and many colors to have the same size. To obtain both, alternate random decrements with a preference for colors that have received the fewest decrements.

Start every exponent $\log M_c$ at $\lfloor2m/3\rfloor$ and run $T=\lfloor Db/(100s)\rfloor$ steps. At each step choose a uniform length of $I$. With probability $1/2$ choose a uniform color there and otherwise choose one with the fewest previous decrements there, breaking ties by a fixed ordering. Decrease its exponent by $6s$. Freeze at the first state with any ineligible color. For the block use the sizes just before a uniformly selected step. The walk is independent of the machines' behavior and is common to all tags.

Let $\sigma$ be the first ineligible time. Before $\sigma$ every color has probability at least $1/(2D)$ of being selected. Weight Lemma~\ref{lem:opot} by these probabilities and sum. The left side is at least $p\sum_c e_c/(8D)$ and the right side is the expected potential drop plus $C/L$. Telescope the stopped potential, which is between $0$ and $p$. Bounding $\sum_c e_c$ by $D$ on frozen steps gives
\begin{equation}\label{eq:owalk}
     \E_{\rm walk}\sum_c e_c\le
     8D/T+8CD/(pL)+D\Pr[\sigma\le T].
\end{equation}

\begin{lemma}[Concentration of the scales]\label{lem:oband}
The last term of \eqref{eq:owalk} is $o(1/b)$. With probability $1-o(1)$ simultaneously at every $m\in I$, some common exponent occurs on at least $R/50$ colors.
\end{lemma}
\begin{proof}
Run the walk without stopping. Each length receives at most $Rb/(50s)$ steps except with probability at most $|I|\exp(-\Omega(Rb/s))$ in total, by the binomial upper tail. Condition on such a schedule. At one length, write $X_i(u)$ for the decrements of color $i$ after $u$ local steps. Let $Z_i(u)$ be the maximum, over all suffixes of these steps including the empty one, of the number of uniform-branch increments of $i$ minus the suffix length divided by $R$. Immediately before its last greedy increment a color was at or below the then average. After that increment it receives only uniform-branch increments. Including the case of no greedy increment,
\[
                         X_i(u)\le u/R+1+Z_i(u).
\]
For fixed $u$ the reversed uniform-branch indicators $B$ for $i$ are independent Bernoulli variables of mean $1/(2R)$. Since
$\E e^{B-1/R}=e^{-1/R}(1+(e-1)/(2R))\le1$,
stopping the exponential supermartingale at its first crossing gives
$\Pr[Z_i(u)\ge w]\le e^{-w}$ for $w>0$. With $w=b/(100s)$ a union bound costs at most $D(T+1)e^{-b/(100s)}$. Otherwise all counts stay at most $3b/(100s)+1$. Even one more decrement leaves the exponent at least $\lfloor m/3\rfloor$ for large $t$. These bounds prove the first assertion since $\log(DT)=O(\log Q+\log b)=o(b/s)$.

Integrating the tail gives $\E\sum_i Z_i(u)\le R$. Changing one independent local choice changes this sum by at most two. Only the uniform-branch counts enter $Z_i$, even if later greedy selections change. Bounded differences therefore gives
\[
            \Pr\big[\textstyle\sum_i Z_i(u)>2R\big]\le e^{-R^2/(2u)}
            \quad(u>0).
\]
The exponent is at least $25sR/b$ in magnitude, so we can sum over all lengths and times. With probability $1-o(1)$ everywhere,
\[
 \sum_i |X_i(u)-u/R|=2\sum_i(X_i(u)-u/R)_+\le6R.
\]
At least half the colors are within $12$ of the average. This interval contains at most $25$ integers, proving the claim.
\end{proof}

By \eqref{eq:oerr} and \eqref{eq:owalk} the expected error for each $h$ is $O(s/b)$. A union bound and Markov give
\begin{equation}\label{eq:otags}
 \Pr\big[\text{some tag has error greater than }2^{-v/2}\big]
              \le O(s\,2^{-v/4})=o(1).
\end{equation}

\topic{From colors to probabilities.}
Given the palettes, any particular label of $c$ has probability $(1-\delta)/(RM_c)$ at each address independently, averaging over the random colors. Its expected count is at least $(1-\delta)2^{m/3}/R$. Simultaneously for all labels and lengths, the counts are within relative $\eta=\min\{1/S,\delta/2\}$ of their means with probability $1-o(1)$. Indeed the smallest mean times $\eta^2$ is at least $2^{b/3-s/4-O(\log Q)}$ for large $t$, which dominates $Q$, so the multiplicative binomial tails suffice. For the common exponent of Lemma~\ref{lem:oband}, take $j=\log(RM_c)\le m$, an integer. Since
\[
          (1-\delta)(1+\eta)\le1,\qquad (1-\delta)(1-\eta)\ge1/2,
\]
these labels all have mass in $[2^{-j-1},2^{-j}]$ and together carry probability at least $1/100$.

\subsection{What an accepting computation can see}\label{sec:ovisible}

For a color $c$ of length $m$ abbreviate its size by $M$ and put $\epsilon=1/S$. We shall prove, simultaneously for every $c$ and nondeterministic oracle circuit $V$ of size at most $S$ on $3m$ bits, that with probability $1-o(1)$,
\begin{equation}\label{eq:ocompare}
           \E_{U_{3m}} V^O \le M^{-1}\sum_{y\in\mathcal Y_c} V^O(y)+4\epsilon .
\end{equation}
The circuit can query every helper tag, adaptively. We charge all query lengths and witness bits to size. Fix a standard Boolean circuit encoding with at most $\exp(O(S^2))$ circuits of size at most $S$. We first make two preparations.

\topic{Negative helper answers.}
A cell $(h,z)$ is inactive if $H(h,z)=0$. Condition on the forward tables, marks, active tokens and independent background. This fixes the accessible oracle. For each circuit and each accepted input fix the lexicographically first accepting witness. The resulting computations are independent of all inactive tokens.

With probability $1-o(1)$, each circuit has an exceptional set $E$ of at most $S^2$ inactive cells containing every inactive cell at which any of its canonical computations probes the exact token. Indeed, at a fixed inactive cell the computations over all inputs try at most $S2^{3m}$ tokens. The chance of hitting the correct one is at most $S2^{3m-4Q}\le S2^{-Q}$. Conditional on the data above these events are independent across inactive cells. A union bound over sets of $S^2$ cells costs at most $2^{(N+v/4)S^2}$. Since $Q\ge N^2$ and $\log S=o(Q)$, the resulting bound permits a union over all circuits and lengths. Below we union bound over \emph{arbitrary} lists $E$. We do not condition the probability estimates on a list being valid.

\topic{Hidden labels and genuine blanks.}
Choose an ordered uniform sample $W=(y_1,\ldots,y_K)$ without replacement from $\mathcal Y_c$. Replace every occurrence of these labels by a blank and denote the visible table by $f_0$. The following reverse description has exactly the same law. Reveal the coloring, sizes, all other palettes and assignments, and the $M-K$ visible labels of $c$. The hidden labels are a uniform ordered sample without replacement from the remaining nonzero $3m$-bit strings outside all revealed palettes at that length. Independently, at each address of $c$ the visible table has probability $(1-\delta)/M$ at each visible label and probability $\delta+K(1-\delta)/M$ at the blank. All marks, including those for labels outside the palette, and the entire token table may be fixed independently of $W$ given the revealed data.

After also fixing $W$, each blank address of $c$ independently stays blank or is restored. Its probability of restoration to any particular $y_i$ is
\begin{equation}\label{eq:orest}
              \frac{1-\delta}{M\delta+K(1-\delta)}\le\frac1{M\delta}.
\end{equation}
A proof selected from $f_0$ can locate blanks, but most of those blanks are genuine.

\topic{A predicate for the analysis.}
Fix $V$, any list $E$ of at most $S^2$ cells and a record $F$ of at most $r=\lfloor\sqrt K\rfloor$ pairs $(x,y)$ of addresses of $c$ and nonzero $3m$-bit strings. The record stores label \emph{values}, not positions in $W$. Define an unrestricted Boolean predicate $B=B_{V,E,F}$ from these fixed data, the visible table, the coloring, the marks, the tokens and the background. It neither sees $W$ nor checks whether the labels in $F$ are hidden.

The predicate asks for an accepting computation of $V$ with forward replies from $f_0$. Protect every address of $c$ read by this computation. A protected address cannot appear as the first coordinate of any pair in $F$. Answer background queries normally. On a helper query at $(h,z)$ return zero if $(h,z)\in E$ or the proposed token differs from $\tau_{h,z}$. Otherwise require an answer of one justified by one of the following rules. Without a justification the proposed computation is inadmissible.

\begin{enumerate}
\item \emph{Marked pair.} Exhibit a realized kept path to $z$ for $P_h$ in $f_0$ and a kept path certifying a marked alternative address for one of its pairs. Protect all addresses of $c$ actually read in both paths. A forced read in the hypothetical path needs no protection, but ordinary reads of that address elsewhere do.
\item \emph{Absence.} Require that no kept path of $P_h$ in $f_0$ outputs $z$. For every $(x,y)\in F$ with $|A_c(z,y)|\le M/L$, require $x\notin A_c(z,y)$. Here $A_c$ is for tag $h$, and all replies outside $c$ agree in the two tables.
\end{enumerate}
For every accepting input take the first admissible proof in a fixed total ordering, including all choices of rules and paths. The order is independent of restorations.

\begin{lemma}[Transfer in both directions]\label{lem:otransfer}
Suppose $E$ is valid for $V$ and $F$ consists of actual restorations.
\begin{enumerate}
\item For any fixed full data and such a circuit chosen before sampling $W$, except with probability $o(1)$ over $W$,
\[
             \E_{U_{3m}} B\ge\E_{U_{3m}}V^O-\epsilon
\]
simultaneously for every such record $F$.
\item Suppose every actual set larger than $M/L$ at color $c$ is marked. An accepting visible proof is valid in the full oracle unless a protected address is restored, or an absence call acquires a restored pair $(x,y)$ with $x\in A_c(z,y)$ and $|A_c(z,y)|\le M/L$.
\end{enumerate}
\end{lemma}
\begin{proof}
For part 1 choose supporting paths for each positive marked answer of a canonical full computation before sampling $W$. If none of its direct reads of $c$ or the ordinary reads of $c$ in its supports is hidden, the proof transfers. Full absence persists since turning replies into blanks cannot create a kept path. No actual restored pair can violate the record condition at such an output, as that pair would realize a full path. Negative probes are handled by $E$. All protected addresses on the transferred proof avoid every actual record. At most $S(1+2Q)$ reads are involved. The expected uniform mass lost is at most
$S(1+2Q)K/M=o(\epsilon)$, so Markov proves part 1.

For part 2, in the absence of a protected restoration, direct reads and the two supports of every marked answer survive. A new kept path in an absence call must use a restored address of $c$. If the corresponding set is larger than $M/L$, the marked pair itself gives $H(h,z)=1$. If no path appears, absence still justifies the answer. This leaves exactly the two possible obstructions listed.
\end{proof}

\subsection{Repairing many proofs at once}\label{sec:orepair}

It is possible for one restoration to invalidate many chosen proofs. The next argument counts records of obstructions, independently of how many proofs each obstruction affects.

\begin{lemma}[Short records]\label{lem:orepair}
In the joint experiment for $c$ the following hold except with probability $o(1/D)$.
\begin{enumerate}
\item For every $V,E,F$ as above,
\begin{equation}\label{eq:oemp}
             K^{-1}\sum_{j=1}^K B_{V,E,F}(y_j)\ge
                        \E_{U_{3m}}B_{V,E,F}-\epsilon .
\end{equation}
\item For every $V,E$ there is a record of fewer than $r$ actual restorations for which none of the canonical visible proofs on accepted sample inputs has either obstruction of Lemma~\ref{lem:otransfer}.
\end{enumerate}
\end{lemma}
\begin{proof}
First fix the visible data before revealing $W$. For a specified $V,E,F$ the predicate $B$ is fixed. The sampling population differs from $U_{3m}$ in total variation by at most $(1+R2^{2m/3})2^{-3m}=o(\epsilon)$. The sampling-without-replacement tail for \eqref{eq:oemp} is $\exp(-\Omega(K\epsilon^2))$. There are at most $\exp(\poly(S)+O(Qr))$ possible descriptions, including the actual label strings in the record. Since $K$ dominates every fixed power of $S$, the total failure probability is still $\exp(-\Omega(K\epsilon^2))$.

Now also fix $W$, leaving restorations random. For each $V,E$ start with the empty record. Compute the canonical visible proof on each sample input accepted by the current predicate. Check the two obstructions as syntactic conditions, regardless of whether $E$ is valid or the large sets are marked. If an obstruction occurs, append one offending actual pair $(x,y_i)$ and recompute \emph{all} proofs. An occurrence of the same pair is thereafter forbidden, either by protection or by the record condition on absence. Stop when there is no obstruction.

For a proposed prefix of the record all canonical proofs are fixed without seeing the restorations. Each has at most $S(1+2Q)$ protected addresses and $S$ absence calls. At each label $y_i$ the latter contribute at most $SM/L$ candidate addresses. Over the $K$ inputs and $K$ labels there are at most $K^2 S(1+2Q+M/L)$ possible next pairs. Any realizable record uses distinct addresses, since a pair cannot recur and an address cannot be restored to two labels. For a fixed candidate sequence of length $r$, the probability of all its restorations is at most $(M\delta)^{-r}$ by \eqref{eq:orest} and independence. Thus the probability of any such sequence is at most
\begin{equation}\label{eq:otree}
       \left[\frac{K^2 S(1+2Q+M/L)}{M\delta}\right]^r
                 \le \left[L^{-5/8+o(1)}\right]^r .
\end{equation}
Here $K=1/\delta\le L^{1/8}$, $M\ge2^{\lfloor b/3\rfloor}$ and $\log S=o(s)$. The bound permits a union over all $V,E$ and colors. We counted the tree of possible sequences before observing the restorations. Conditioning on the success of an earlier repair could instead bias the next restoration.
\end{proof}

\topic{Completing the comparison.}
For a full table violating \eqref{eq:ocompare} at $c$, select a violating $V$ before sampling $W$. Suppose the global marking and token events hold, and take a valid $E$. With conditional probability $1-o(1)$ over $W$, Lemma~\ref{lem:otransfer}(1) applies and the empirical mean of the fixed full $V^O$ on $W$ is at most its palette mean plus $\epsilon$ by sampling without replacement. On the good event of Lemma~\ref{lem:orepair} the terminal record then gives
\[
\begin{aligned}
 \E_{U_{3m}}V^O &\le \E_{U_{3m}}B+\epsilon\\
 &\le K^{-1}\textstyle\sum_j B(y_j)+2\epsilon\\
 &\le K^{-1}\textstyle\sum_j V^O(y_j)+2\epsilon\\
 &\le M^{-1}\textstyle\sum_{y\in\mathcal Y_c}V^O(y)+3\epsilon ,
\end{aligned}
\]
a contradiction. Thus every such violating full table forces failure of Lemma~\ref{lem:orepair} with conditional probability at least $1/2$. Its probability is bounded by twice the \emph{unconditional} joint failure bound. We can sum this over $D$ colors and then add the two global failure probabilities once. This proves \eqref{eq:ocompare}.

Average \eqref{eq:ocompare} over the $R$ colors at length $m$. The count estimate after \eqref{eq:otags} puts the resulting mixture of uniform palettes within $\delta+\eta$ of $f_m(U_m)$ in total variation, including blank mass. Since $\delta+\eta\le2/S$ for large $t$, the one-sided advantage is at most $6/S$ simultaneously for all $m\in I$ and all circuits of size at most $S$.

\subsection{A single oracle at all lengths}\label{sec:ostages}

Enumerate clocked deterministic oracle machines with advice, repeating each infinitely often with its fixed exponent $d$. Make the maps total by enforcing the clock and returning $0^N$ on malformed outputs. Use disjoint prefixes and self-delimiting encodings for forward and helper queries. A helper query encodes $N,h,z$ and a $4Q$-bit token. Its length exceeds $Q$ and is polynomial in $N$ for each repeated machine. All unused queries return zero.

At stage $i$ choose $t$ large enough that $t\ge i(d+1)$ and $b$ exceeds the preceding $S$. The forward blocks are disjoint. At its stage a machine sees only previous helpers and forward lengths at most $Q$. Its own helper is therefore well defined. Later helpers have length greater than $S$ and are inaccessible even to the circuits studied in this block.

Choose the block experiments independently between stages, including the marks and tokens. At lengths $m$ in the gaps choose independent uniform injections from $m$ to $3m$ bits. Define the helpers in stage order. All accessible outside forward data and earlier helpers are independent of the current block. The estimates are uniform in these data. We do not condition on success at other stages.

Choose the lengths deterministically before sampling the oracle. At stage $i$ take $t$ large enough that the probability of any failure of the following three properties combined is at most $2^{-i}$:
\begin{enumerate}
\item every tag has helper error at most $2^{-v/2}$, by \eqref{eq:otags},
\item every block length has a band of mass at least $1/100$, by Lemma~\ref{lem:oband} and the count estimate,
\item the advantage of every size-$S$ test at every block length is at most $6/S$, by Section~\ref{sec:orepair}.
\end{enumerate}
Borel--Cantelli gives all three properties eventually. For each fixed $e$ we have $m^e\le Q^e<S$ and $6/S<m^{-e}$ throughout sufficiently late blocks, since $\log Q=dt^2$ and $\log S=v^3\ge t^3$.

\topic{Security in the gaps.}
If $m$ is before the next block then $m<2^{v_{\rm next}}$, while $v_{\rm next}=o(t_{\rm next}^2)$. Hence the next helper is eventually inaccessible at every fixed polynomial budget in $m$. Earlier helpers are independent of this gap length. Fix a circuit of size at most $m^e$, put $\rho=m^{-e}$ and fix all accessible data other than the injection at $m$.

Hide a uniform set of $k=\lfloor2^{m/2}\rfloor$ seed addresses. Let $B$ accept exactly those inputs having a proof avoiding the hidden addresses. It depends only on the visible injection and hidden addresses, and is bounded by full acceptance. On any full injection with advantage greater than $\rho$, fixed accepting proofs on uniform inputs lose expected mass at most $m^e k/2^m$. The full acceptance on hidden images exceeds its full image average by more than $\rho/4$ with probability $o(1)$ by sampling without replacement. Thus with probability at least $1/2$ over the hidden set the uniform mean of $B$ exceeds its hidden-image mean by at least $\rho/2$.

Conversely, conditional on the hidden addresses and visible values, the hidden images are sampled without replacement from a population within $2^{-2m}$ of uniform on $3m$ bits. The deviation for the fixed $B$ has probability $\exp(-\Omega(k\rho^2))$. Doubling this bound and summing over circuits gives a summable sequence in $m$. Borel--Cantelli and a countable intersection over $e$ prove gap security. The band property holds with $j=m$ by injectivity.

\topic{Conclusion of the proof of Theorem~\ref{head:B}.}
Fix an oracle in the resulting probability-one event. Reading its forward table gives $G$ at every length. For each clocked machine a test hardwires its actual advice string, guesses a $4N^d$-bit token and makes the query \eqref{eq:oswitch}. It need not recognize the stages assigned to the machine. At all sufficiently late assigned stages, simultaneously for every allowed tag, it accepts every nonmember with error at most $2^{-v/2}\le 2^{-t/2}$. For the empty advice string the test is uniform. The positive conclusion uses \eqref{eq:knownscale} in this same oracle. \hfill$\square$

\begin{corollary}[Locating the scale]\label{cor:locate}
In the oracle of Theorem~\ref{head:B}, no uniform triple-stretch one-sided generator admits a polynomial-time oracle procedure listing a bounded number of candidate scales, one of which captures constant probability in a band of fixed width at every sufficiently large length.
\end{corollary}
\begin{proof}
For width $w$ replace $\theta$ in Section~\ref{sec:bandproof} by $\min\{m,j+w\}$ for a band $[2^{-j-w},2^{-j}]$ of mass $c>0$. The second moment is then at most $1+2^{w+4}/c$. A copied constant-length tag for the list gives a uniform map with persistent constant error, contradicting Theorem~\ref{head:B}.
\end{proof}

\section{Amplification, short descriptions and uniform inputs}\label{sec:constant}

Consider the following property of a uniform polynomial-time length-preserving map $F_n$. For some absolute $\delta>0$, every polynomial-size NP test satisfies
\begin{equation}\label{eq:ce-conj}
       \Pr_{y\gets U_n}[T(y)\ne C_F(y)]\ge\delta
\end{equation}
persistently. Theorem~\ref{head:B} rules out a relativizing derivation from $\Gen$. We study the implications of \eqref{eq:ce-conj} for singleton fibers, give one fixed map that is complete for it, study what becomes possible for general $\coNP$ languages, and show how a computable band gives hardness for time-bounded incompressibility. We conclude with a quantitative example for the particular map of Lemma~\ref{lem:spread}, and with a second oracle, of stretched-exponential security, under which every construction that calls the generator once and hashes the seed linearly has error $o(1)$.

\subsection{Hard singleton fibers and short descriptions}\label{sec:ce-bridge}

Following \cite{short,hsf}, fix a plain universal Turing machine $U$ with $O(T \log(T+2))$ simulation overhead and let $t : \N \to \N$ be an admissible clock (polynomially bounded, efficiently computable, $t(N) \ge N^{1 + \gamma}$ for some $\gamma > 0$). Write $\High_N^t(x) := \ind\{K_U^t(x) > N - 2\}$ and $\Low_N^t := \{x \in \bits^N : \High_N^t(x) = 0\}$. For a uniform polynomial-time map $g_n : \bits^n \to \bits^{\ell(n)}$, write $\Inj(g_n) := \{x \in \bits^n : g_n^{-1}(g_n(x)) = \{x\}\}$ and
\[
  \Fail_g(A) := \Pr_{x \sim U_n}\bigl[x \in \Inj(g_n) \land A(g_n(x)) \ne x\bigr].
\]

\begin{proposition}[Bridge to hard-singleton density and $\High_N^t$]\label{prop:ce-bridge}
For deterministic nonuniform circuits ($\pp$), the following three assertions are equivalent:
\begin{enumerate}
  \item There exist a uniform polynomial-time length-preserving map $F_n : \bits^n \to \bits^n$ and a constant $\delta > 0$ such that every polynomial-size circuit family $T \in \pp$ satisfies $\Pr_{y \gets U_n}[T(y) \ne \ind\{y \notin \im F_n\}] \ge \delta$ persistently.
  \item There exist a uniform polynomial-time map $g$ and a constant $\delta' > 0$ such that every polynomial-size inverter $A \in \pp$ satisfies $\Fail_g(A) \ge \delta'$ persistently (constant hard-singleton density).
  \item For every admissible clock $t$ (equivalently, some admissible clock $t$), there is a constant $\varepsilon > 0$ such that every $T \in \pp$ satisfies $\Pr_{y \gets U_N}[T(y) \ne \High_N^t(y)] \ge \varepsilon$ persistently.
\end{enumerate}
For nondeterministic circuits ($\npp$), the chain $(3_{\NP}) \Rightarrow (1_{\NP}) \Rightarrow (1_{\mathsf{P}}) \Leftrightarrow (2_{\mathsf{P}}) \Leftrightarrow (3_{\mathsf{P}})$ holds, where $(1_{\NP})$ is~\eqref{eq:ce-conj} and $(3_{\NP})$ is constant-error $\npp$ hardness of $\High_N^t$.
\end{proposition}

\begin{proof}
The equivalence $(2) \Leftrightarrow (3)$ for $\pp$ is \cite[Theorem~1]{hsf}. For $(3) \Rightarrow (1)$ (holding identically for both $\pp$ and $\npp$), define $F_N : \bits^N \to \bits^N$ by ignoring its first bit and using the remaining $N - 1$ bits to index all $2^{N-1} - 1$ plain programs of length at most $N - 2$ plus a spare symbol $\bot$ (mapping $0^{N-1} \mapsto \bot$ and $0^r 1 p \mapsto p$), simulating the indexed program for $t(N)$ steps and outputting its $N$-bit result (or $0^N$ on timeout, non-$N$-bit output, or $\bot$). For all large $N$, $0^N \in \Low_N^t$, so $\im F_N = \Low_N^t$ exactly and $\ind\{y \notin \im F_N\} = \High_N^t(y)$.

For $(1) \Rightarrow (2)$ (adapting the fiber-bounding argument of \cite[Section~2]{hsf}), let $F_n : \bits^n \to \bits^n$ satisfy~(1) with constant $\delta > 0$, and set $B := \lceil 2/\delta \rceil$. For any polynomial-size inverter $A \in \pp$, define the deterministic polynomial-size circuit $T_A(y) := \ind\{F_n(A(y)) \ne y\}$. Whenever $y \notin \im F_n$, $T_A(y) = 1$ with zero false negatives, so $T_A$ errs only on the missed image set $E := \{y \in \im F_n : F_n(A(y)) \ne y\}$. Thus $|E| \ge \delta 2^n$. Since $\sum_{y} |F_n^{-1}(y)| = 2^n$, fewer than $2^n / B \le \frac{\delta}{2} 2^n$ strings $y$ have $|F_n^{-1}(y)| > B$. Therefore at least $\frac{\delta}{2} 2^n$ distinct strings $y \in E$ satisfy $1 \le |F_n^{-1}(y)| \le B$, and each contributes at least one preimage $x \in \bits^n$, yielding
\[
  \Pr_{x \sim U_n}\bigl[|F_n^{-1}(F_n(x))| \le B \;\land\; F_n(A(F_n(x))) \ne F_n(x)\bigr] \ge \frac{\delta}{2}.
\]
Fix the constant integer $b := \lceil \log(8 B / \delta) + 1 \rceil$ so that $B \cdot 2^{-b} < \delta / 8$, and define the uniform polynomial-time map $g(x, H) := (F_n(x), H, H(x))$, where $H : \bits^n \to \bits^b$ is a uniform binary affine map of length $b(n+1)$ (to cover every input length $M$, take $n := \lfloor (M - b)/(b+1) \rfloor$ and copy the remaining $M - (b+1)n - b \le b$ input bits verbatim to the output, preserving singletons and failure probabilities exactly). Every $x$ with $|F_n^{-1}(F_n(x))| \le B$ becomes a singleton of $g$ except with probability at most $(B - 1) 2^{-b} < \delta / 8$ over $H$. Given any polynomial-size inverter $A_g \in \pp$ for $g$, for each fixed $H$ define $A_H(y)$ by running $A_g(y, H, v)$ over all $2^b = O(1)$ values $v \in \bits^b$ and returning the first candidate $x'$ with $F_n(x') = y$. Averaging over $H$ and hardwiring a best choice $H^*$ produces a deterministic polynomial-size circuit $A_{H^*} \in \pp$ whose failure probability on bounded-fiber inputs is at most $\Fail_g(A_g) + (B - 1) 2^{-b} < \Fail_g(A_g) + \frac{\delta}{8}$, forcing $\Fail_g(A_g) \ge \frac{\delta}{2} - \frac{\delta}{8} = \frac{3\delta}{8}$. Finally, $(1_{\NP}) \Rightarrow (1_{\mathsf{P}})$ is immediate since $\pp \subseteq \npp$.
\end{proof}

Proposition~\ref{prop:ce-bridge} explains why proving~\eqref{eq:ce-conj} from unstructured polynomial-security $\Gen$ is subtle: it would automatically imply constant hard-singleton density and constant-error $\pp$ hardness of $\High_N^t$, settling the irregular-fiber isolation frontier studied in \cite{hsf,iso}. Moreover, just as Lemma~\ref{univ} gives one fixed universal map for $\Gen$, the property~\eqref{eq:ce-conj} has a single unconditional complete map.

\begin{proposition}[Universal complete map for the constant-error conjecture]\label{prop:universal-ce}
There exists one fixed, unconditional deterministic polynomial-time length-preserving map $F_n^{\mathrm{univ}} : \bits^n \to \bits^n$ such that~\eqref{eq:ce-conj} holds persistently for some uniform polynomial-time length-preserving map against $\npp$ (respectively, against $\pp$) if and only if it holds persistently for $F_n^{\mathrm{univ}}$ itself.
\end{proposition}

\begin{proof}
Fix a universal deterministic multitape simulator $U_{\mathrm{sim}}(e, 1^m, x)$ enumerating all deterministic Turing machines $M_1, M_2, \dots$ so that every polynomial-time machine running in time $O(m^d)$ admits a padded code $e \ge d + 1$ simulated within $m^{e + 1}$ steps of $U_{\mathrm{sim}}$ for all sufficiently large $m$. For $n < 16$ set $F_n^{\mathrm{univ}}(s) := 0^n$; for $n \ge 16$, set $E(n) := \lfloor \frac{1}{2}\log n \rfloor \ge 2$ and parse $s \in \bits^n$ as follows:
\begin{itemize}
  \item If $s = 0^{e - 1} 1 x p$ with $1 \le e \le E(n)$, $m := \lfloor (n - e)^{1/e} \rfloor \ge 1$, $|x| = m$, and $|p| = n - e - m \ge 0$, run $U_{\mathrm{sim}}(e, 1^m, x)$ for at most $m^{e + 1} \le (n - e)^{1 + 1/e} \le n^2$ steps. If it halts with an $m$-bit output $y \in \bits^m$, output $0^{e - 1} 1 y p \in \bits^n$; otherwise output $0^n$.
  \item If $s$ begins with $0^{E(n)}$, output $0^n$.
\end{itemize}
These two cases cover every $s$. Because $0^n$ begins with at least $E(n)$ zeros, the valid prefix cylinders $0^{e - 1} 1 \bits^{n - e}$ ($1 \le e \le E(n)$) are pairwise disjoint and disjoint from $0^n$. Now suppose a uniform polynomial-time length-preserving map $F_m : \bits^m \to \bits^m$ satisfies~\eqref{eq:ce-conj} persistently with constant $\delta > 0$ against $\npp$ (resp.\ $\pp$). Pick a code $e^*$ for $F_m$ simulated within $m^{e^* + 1}$ steps for all $m \ge m_0$. For any polynomial size bound $n^c$, set $S'(m) := (2(m+1)^{e^*} + e^*)^c = \poly(m)$ and let $m_1 \ge m_0$ be large enough that every $\NP$ (resp.\ $\mathsf{P}$) circuit of size at most $S'(m)$ errs on at least a $\delta$ fraction of $U_m$ for $F_m$ at every $m \ge m_1$. For every $n$ large enough that $E(n) \ge e^*$ and $m(n) := \lfloor (n - e^*)^{1/e^*} \rfloor \ge m_1$, we have $n^c \le S'(m(n))$, and on the $2^{-e^*}$-density cylinder $0^{e^* - 1} 1 \bits^{n - e^*}$ we have $0^{e^* - 1} 1 y p \in \im F_n^{\mathrm{univ}} \iff y \in \im F_{m(n)}$. Averaging any size-$n^c$ circuit $T_n$ over $p \sim U_{n - e^* - m(n)}$ yields error at least $2^{-e^*} \delta$ on $U_n$. The converse is immediate.
\end{proof}

\subsection{Monotone amplification against nondeterministic tests}\label{sec:conp-amp}

If we drop the length-preservation constraint and ask instead for a $\coNP$ predicate achieving constant (indeed near-optimal $1/2 - n^{-\alpha_0}$) error on uniform inputs against $\npp$, we can amplify mild hardness directly without ever negating the $\NP$ test. This adapts the monotone amplification framework of O'Donnell \cite{odo02} and Healy--Vadhan--Viola \cite{hvv04} to nondeterministic circuits via Lemma~\ref{trim}, Harris's inequality \cite{har60}, and Strassen's monotone coupling \cite{str65}.

\begin{lemma}[One-sided monotone lifting via Harris--Strassen coupling]\label{lem:monotone-lift}
Let $f : \bits^m \to \bits$ be a Boolean function, let $\alpha \le 2^{-m}\ind_{f=1}$ and $\beta \le 2^{-m}\ind_{f=0}$ be submeasures of common mass $a > 0$ satisfying $\alpha / a \preN \beta / a$, and write $\mu := 2a$ for the density of the balanced hardcore distribution $H := \frac{1}{2}(\alpha/a) + \frac{1}{2}(\beta/a)$. For any integer $t = \poly(m)$ and any monotone Boolean function $g : \bits^t \to \bits$, consider the composed function $G(x_1, \dots, x_t) := g(f(x_1), \dots, f(x_t))$ on $U_m^{\otimes t}$. Express each draw $x_i \sim U_m$ as the mixture $\mu H + (1 - \mu)\overline{H}$: let $S \subseteq [t]$ be the random subset of hardcore coordinates (each independently in $S$ with probability $\mu$), let $z_{\overline{S}} := (x_i)_{i \notin S}$ be independent draws from $\overline{H}$, and let $h_{S, z_{\overline{S}}}(b_S) := g(b_S, (f(x_i))_{i \notin S})$ be the restricted monotone function on $b_S \sim U_S$ with $p_1(S, z_{\overline{S}}) := \Pr_{b_S \sim U_S}[h_{S, z_{\overline{S}}}(b_S) = 1]$ and $p_0 := 1 - p_1$. Then every polynomial-size $\NP$ circuit $T$ on $(\bits^m)^t$ satisfies
\begin{equation}\label{eq:monotone-err}
  \Pr_{x \sim U_m^{\otimes t}}\bigl[T(x) \ne G(x)\bigr]
  \;\ge\; \E_{S, z_{\overline{S}}}\bigl[\min\{p_1(S, z_{\overline{S}}),\; p_0(S, z_{\overline{S}})\}\bigr] - \negl(m).
\end{equation}
\end{lemma}

\begin{proof}
Fix any realization $(S, z_{\overline{S}})$ for which $h := h_{S, z_{\overline{S}}} : \bits^S \to \bits$ is nonconstant (when $h$ is constant, $\min\{p_1, p_0\} = 0$ and the conditional error is trivially nonnegative). Let $A := h^{-1}(1)$ (a nonempty proper upset of $\bits^S$), $\overline{A} := h^{-1}(0)$, $D_1 := U_S \mid A$, and $D_0 := U_S \mid \overline{A}$. For any increasing function $\phi : \bits^S \to \R$, Harris's inequality \cite{har60} on the product cube $\bits^S$ gives $\E_{U_S}[\phi \cdot \ind_A] \ge \E_{U_S}[\phi] \cdot \E_{U_S}[\ind_A]$, whence $\E_{D_1}[\phi] \ge \E_{U_S}[\phi] \ge \E_{D_0}[\phi]$.

We recall the finite max-flow proof of Strassen's theorem \cite{str65} on the poset $\bits^S$: construct the directed network with source $s$ connected to $x \in \bits^S$ by capacity $D_1(x)$, edges $x \to y$ of capacity $\infty$ whenever $x \ge y$ coordinatewise, and edges $y \to t_{\mathrm{sink}}$ of capacity $D_0(y)$. By max-flow min-cut, a coupling $(B^{(1)}, B^{(0)})$ of $(D_1, D_0)$ satisfying $B^{(1)} \ge B^{(0)}$ with probability $1$ exists if and only if every subset $U \subseteq \bits^S$ satisfies $D_1(U^\uparrow) \ge D_0(U)$, where $U^\uparrow := \{x \in \bits^S : \exists y \in U,\, x \ge y\}$ is the upward closure. Since $U \subseteq U^\uparrow$ and $\ind_{U^\uparrow}$ is increasing, $D_1(U^\uparrow) \ge D_0(U^\uparrow) \ge D_0(U)$, so a monotone coupling $(B^{(1)}, B^{(0)})$ exists.

For each $b \in \bits^S$, let $P(b)$ denote the product distribution on $(\bits^m)^S$ assigning $\alpha/a$ to coordinates with $b_i = 1$ and $\beta/a$ to coordinates with $b_i = 0$. Write $q_1(S, z_{\overline{S}}) := \Pr_{x_S \sim P(D_1)}[T(x_S, z_{\overline{S}}) = 1]$ and $q_0(S, z_{\overline{S}}) := \Pr_{x_S \sim P(D_0)}[T(x_S, z_{\overline{S}}) = 1]$. Conditional on $(S, z_{\overline{S}})$, the test's success probability is $p_1 q_1 + p_0(1 - q_0)$. Checking both cases $p_1 \ge p_0$ and $p_0 > p_1$ gives
\[
  p_1 q_1 + p_0(1 - q_0)
  = \begin{cases}
    p_0 + (p_1 - p_0) q_1 + p_0(q_1 - q_0) \le p_1 + p_0(q_1 - q_0) & \text{if } p_1 \ge p_0,\\
    p_0 - (p_0 - p_1) q_0 + p_1(q_1 - q_0) \le p_0 + p_1(q_1 - q_0) & \text{if } p_0 > p_1,
  \end{cases}
\]
so in both cases $\Pr[T(x) \ne G(x) \mid S, z_{\overline{S}}] \ge \min\{p_1, p_0\} - \min\{p_1, p_0\}\cdot (q_1 - q_0)$.

To bound $\E_{S, z_{\overline{S}}}[\min\{p_1, p_0\}(q_1 - q_0)]$, expand $q_1 - q_0$ for each realization $(b^{(1)}, b^{(0)})$ of the Strassen coupling along the coordinatewise hybrid $w^{(0)}, w^{(1)}, \dots, w^{(t)} \in \bits^S$ defined by $w^{(i)}_j := b^{(0)}_j$ for $j \le i$ and $w^{(i)}_j := b^{(1)}_j$ for $j > i$ ($j \in S$), so that $w^{(0)} = b^{(1)}$ and $w^{(t)} = b^{(0)}$. Step $i \in \{1, \dots, t\}$ changes coordinate $i$ from $1$ to $0$ whenever $i \in S$ and $b^{(1)}_i = 1 > 0 = b^{(0)}_i$ (and leaves $w^{(i)} = w^{(i-1)}$ otherwise). Conditional on $(S, z_{\overline{S}}, b^{(1)}, b^{(0)})$ and on all other coordinates $x_{-i}$ (drawn from $P(w^{(i-1)}_{-i})$ on $S \setminus \{i\}$ and $z_{\overline{S}}$ on $\overline{S}$), each changing step evaluates the restricted $\NP$ circuit $T_{i, x_{-i}}(x_i) := T(x_1, \dots, x_i, \dots, x_t)$ of size at most $|T|$ in the single allowed direction $\alpha/a \preN \beta/a$, giving difference at most $\max_{|T'| \le |T|} \Adv_{T'}(\alpha/a, \beta/a) \ge 0$. Weighting by the nonnegative factor $\min\{p_1, p_0\} \cdot \ind\{i \in S \land b^{(1)}_i = 1 > b^{(0)}_i\} \in [0, 1/2]$, taking expectations, and summing over $i = 1, \dots, t$ yields
\[
  \E_{S, z_{\overline{S}}}\bigl[\min\{p_1, p_0\}(q_1 - q_0)\bigr]
  \le \frac{t}{2} \cdot \max_{|T'| \le |T|} \Adv_{T'}(\alpha/a, \beta/a)
  = t \cdot \negl(m) = \negl(m).
\]
Taking expectations over $(S, z_{\overline{S}})$ establishes~\eqref{eq:monotone-err}.
\end{proof}

\begin{theorem}[One-sided hardness amplification within $\coNP$ against $\npp$]\label{th:conp-amp}
Suppose a uniform predicate $f_0 \in \coNP$ has persistent error $\Pr_{y \gets U_m}[T(y) \ne f_0(y)] \ge m^{-a}$ against every polynomial-size $\NP$ circuit family (for a fixed constant $a \ge 1$). Set $\alpha_0 := 1 / (3a + 12) > 0$.
\begin{enumerate}
  \item There exists a language $L \in \coNP / O(\log n)$ (equivalently, a uniform polynomial-size menu of $\coNP$ languages, one active index per length $n$) such that every polynomial-size $\NP$ circuit $T$ satisfies
  \begin{equation}\label{eq:amp-half}
    \Pr_{x \gets U_n}\bigl[T(x) \ne L(x)\bigr] \;\ge\; \frac{1}{2} - \frac{1}{n^{\alpha_0}}
  \end{equation}
  persistently.
  \item If the density $p_0(m) := \Pr_{y \gets U_m}[f_0(y) = 1]$ is approximable in deterministic $\poly(m)$ time to additive accuracy $O(m^{-2a - 6})$ (in particular, if $f_0$ is already balanced within that tolerance), then $L$ lies uniformly in $\coNP$ with zero advice.
\end{enumerate}
\end{theorem}

\begin{proof}
We first take $a$ rational so that the depth below is efficiently computable by comparing powers. Fix a large base length $m$, put $\delta_0 := m^{-a}$, and set $\varepsilon := m^{-1}$. Let $\mu_0(y) := 2^{-m}\ind\{f_0(y) = 1\}$ and $\nu_0(y) := 2^{-m}\ind\{f_0(y) = 0\}$. Since $\Pr_{y \gets U_m}[T(y) \ne f_0(y)] = \mu_0(T=0) + \nu_0(T=1) \ge \delta_0$ persistently against $\npp$, Lemma~\ref{trim} applied to $(\mu_0, \nu_0)$ produces submeasures $\alpha \le \mu_0$ and $\beta \le \nu_0$ of common mass $a_0 := \delta_0 / 3$ with $\alpha/a_0 \preN \beta/a_0$.

Define the explicit nondecreasing depth $d := d_{1A} + d_{1B} + d_{2A} + d_{2B}$, where
\[
  d_{1A} := \Bigl\lceil \frac{\ln(0.06 / \delta_0)}{\ln 1.48} \Bigr\rceil,\qquad
  d_{1B} := 8,\qquad
  d_{2A} := 9,\qquad
  d_{2B} := \Bigl\lceil \frac{\ln(0.2 / \varepsilon^2)}{\ln 1.25} \Bigr\rceil,
\]
and set the grid size $M := 2^{\ell_M}$ with $\ell_M := \lceil \log(2000 \cdot (3/2)^d / \varepsilon) \rceil = O(\log m)$. Let $p_0 := \Pr_{y \gets U_m}[f_0(y) = 1]$, and let $\hat{p}_0 \in [0, 1]$ denote either the exact value $p_0$ (in part~(1), where $1 + \ell_M$ bits of advice specify the branch and $j^*$ below) or a deterministic $\poly(m)$-time approximation satisfying $|\hat{p}_0 - p_0| \le \tau_p := 1 / (2M)$ (in part~(2), noting $2M = O((3/2)^d / \varepsilon) = O(m^{1.04 a + 4.64}) = o(m^{2a + 6})$).
\begin{itemize}
  \item If $\hat{p}_0 \ge 1/2$, set $j^* := \lfloor M(1 - \frac{1}{2 \hat{p}_0}) \rfloor \in \{0, \dots, \lfloor M/2 \rfloor\}$ and define on $(r, y) \in \bits^{\ell_M} \times \bits^m$ (reading $r \in \{0, \dots, M-1\}$) the $\coNP$ predicate $f_*(r, y) := \ind\{r \ge j^*\} \land f_0(y)$. Then $1 - j^*/M = \frac{1}{2\hat{p}_0} + \theta$ with $0 \le \theta < 1/M$ and $1 - j^*/M \ge 1/2$, so $\Pr[f_* = 1] = \frac{1}{2} + \frac{p_0 - \hat{p}_0}{2\hat{p}_0} + \theta p_0$ differs from $1/2$ by at most $\tau_p + 1/M \le \frac{3}{2M}$. The lifted submeasures $\alpha'(r, y) := M^{-1}\ind\{r \ge j^*\}\alpha(y)$, $\beta'(r, y) := M^{-1}\ind\{r \ge j^*\}\beta(y)$ satisfy $\alpha'/a' \preN \beta'/a'$ with common mass $a' = (1 - j^*/M)a_0 \in [\frac{\delta_0}{6}, \frac{\delta_0}{3}]$.
  \item If $\hat{p}_0 < 1/2$, set $j^* := \lfloor M\frac{1/2 - \hat{p}_0}{1 - \hat{p}_0} \rfloor \in \{0, \dots, \lfloor M/2 \rfloor\}$ and define $f_*(r, y) := \ind\{r < j^*\} \lor f_0(y)$ (whose complement $(r \ge j^*) \land \neg f_0(y)$ is in $\NP$). Then $1 - j^*/M = \frac{1}{2(1 - \hat{p}_0)} + \theta$ with $0 \le \theta < 1/M$ and $1 - j^*/M \ge 1/2$, so $\Pr[f_* = 1] = \frac{1}{2} + \frac{p_0 - \hat{p}_0}{2(1 - \hat{p}_0)} - \theta(1 - p_0)$ again differs from $1/2$ by at most $\tau_p + 1/M \le \frac{3}{2M}$, and the identical $(\alpha', \beta')$ on $\{r \ge j^*\}$ have common mass $a' = (1 - j^*/M)a_0 \in [\frac{\delta_0}{6}, \frac{\delta_0}{3}]$.
\end{itemize}
In both cases, $f_*$ is balanced within $|\eta_0| \le \frac{3}{2M} \le \frac{\varepsilon}{1000} (3/2)^{-d}$ (where $\eta_0 := \Pr[f_* = 1] - \frac{1}{2}$) and has hardcore density $\mu' := 2 a' \in [\frac{\delta_0}{3}, \frac{2\delta_0}{3}]$.

Now let $G_m := \MAJ_3^{\circ d} \circ f_*^{\otimes 3^d}$ be the depth-$d$ recursive majority of three on $t := 3^d$ independent copies of $f_*$, operating on $N(m) := 3^d(m + \ell_M)$ bits. Because $\MAJ_3^{\circ d}$ is a self-dual monotone polynomial-size formula, $\neg G_m = \MAJ_3^{\circ d} \circ (\neg f_*)^{\otimes 3^d} \in \NP / O(\log N)$ (guess the leaf values, verify $\NP$ witnesses for every $1$-leaf, and evaluate $\MAJ_3^{\circ d}$), so $G_m \in \coNP / O(\log N)$.

To lower-bound the error of any polynomial-size $\NP$ circuit $T$ on $G_m$, apply Lemma~\ref{lem:monotone-lift}. For any Boolean random variable $h(b_S)$ with $p_1 = \Pr[h = 1]$, $p_0 = 1 - p_1$, and variance $v := p_1(1 - p_1) \in [0, 1/4]$, we have $\min\{p_1, p_0\} = \psi(v) := \frac{1}{2}(1 - \sqrt{1 - 4v})$. Because $\psi''(v) = 2(1 - 4v)^{-3/2} > 0$, $\psi$ is convex on $[0, 1/4)$, so Jensen's inequality gives
\begin{equation}\label{eq:jensen-var}
  \E_{S, z_{\overline{S}}}\bigl[\min\{p_1, p_0\}\bigr]
  = \E\bigl[\psi(\Var(h))\bigr]
  \ge \psi\bigl(\E[\Var(h)]\bigr)
  = \frac{1}{2}\Bigl(1 - \sqrt{1 - 2\Delta_d}\Bigr),
\end{equation}
where $\Delta_r := 2\E[\Var(\MAJ_3^{\circ r}(B_S, z_{\overline{S}}))] = \Pr[G^{(r)}(x) \ne G^{(r)}(x')]$ for two inputs $x, x'$ sharing $(S, z_{\overline{S}})$ and drawing independent fair bits on $S$.

At level $r = 0$, $\Delta_0 = \mu'/2 \in [\frac{\delta_0}{6}, \frac{\delta_0}{3}]$ and $|\eta_0| \le 3/(2M)$. Writing $p_r := \Pr[G^{(r)}(x) = 1] = \frac{1}{2} + \eta_r$, the three-input majority recurrence satisfies $\eta_{r+1} = \frac{3}{2}\eta_r - 2\eta_r^3$ (so $|\eta_r| \le (3/2)^r |\eta_0| \le \varepsilon / 1000$ for all $0 \le r \le d$) and, writing $a_r := p_r - \Delta_r/2$, $b_r := 1 - p_r - \Delta_r/2$, $c_r := \Delta_r/2$:
\[
  \Delta_{r+1}
  = 6 a_r b_r \Delta_r + 6 c_r^2(1 - \Delta_r) + \Delta_r^3
  = \Bigl(\frac{3}{2} - 6\eta_r^2\Bigr)\Delta_r - \frac{3}{2}\Delta_r^2 + \Delta_r^3.
\]
Setting $\gamma_r := \frac{1}{2} - \Delta_r$, direct expansion yields the exact identity
\[
  \gamma_{r+1} = \frac{3}{4}\gamma_r + \gamma_r^3 + 6\eta_r^2\Bigl(\frac{1}{2} - \gamma_r\Bigr).
\]
Since $6\eta_r^2 \le 6 \cdot 10^{-6} \varepsilon^2$ throughout $0 \le r \le d$ and $\Delta \mapsto (\frac{3}{2} - 6\eta_r^2)\Delta - \frac{3}{2}\Delta^2 + \Delta^3$ is strictly increasing on $[0, 1/2]$:
\begin{itemize}
  \item While $\Delta_r < 0.01$, $\Delta_{r+1} \ge 1.48\,\Delta_r$, so $\Delta_r \ge 0.01$ within at most $d_{1A}$ steps.
  \item While $\Delta_r \in [0.01, 0.1)$, $\Delta_{r+1} \ge 1.34\,\Delta_r$, and $0.01 \cdot 1.34^8 > 0.1$, so $\Delta_r \ge 0.1$ ($\gamma_r \le 0.4$) within $d_{1B} = 8$ more steps.
  \item While $\gamma_r \in [0.2, 0.4]$, $\gamma_{r+1} \le 0.92\,\gamma_r$, and $0.4 \cdot 0.92^9 < 0.2$, so $\gamma_r < 0.2$ within $d_{2A} = 9$ more steps.
  \item While $\gamma_r \in [\varepsilon^2, 0.2]$, $\gamma_{r+1} \le (0.75 + 0.04)\gamma_r + 3 \cdot 10^{-6}\varepsilon^2 \le 0.80\,\gamma_r$, so $\gamma_d \le \varepsilon^2$ after $d_{2B}$ more steps (and once $\gamma_r \le \varepsilon^2$, $\gamma_{r+1} < \varepsilon^2$ persists).
\end{itemize}
Hence $\Delta_d \ge \frac{1}{2} - \varepsilon^2$, so~\eqref{eq:monotone-err} and~\eqref{eq:jensen-var} yield error at least $\frac{1}{2}(1 - \sqrt{2\varepsilon^2}) - \negl(m) > \frac{1}{2} - \varepsilon = \frac{1}{2} - m^{-1}$.

Finally, $3^d = O(\delta_0^{-\ln 3 / \ln 1.48} \varepsilon^{-2\ln 3 / \ln 1.25}) = O(m^{2.81 a + 9.85})$, so $N(m) = 3^d(m + \ell_M) = O(m^{3a + 11})$. To cover every input length $n$, choose the largest $m = m(n)$ with $N(m) \le n$ and ignore the remaining $n - N(m)$ bits; then $m(n) = \Omega(n^{1/(3a+11)})$, so for all sufficiently large $n$ the error is at least $\frac{1}{2} - m(n)^{-1} \ge \frac{1}{2} - n^{-\alpha_0}$ with $\alpha_0 = 1/(3a + 12)$. For an arbitrary real $a$, run the construction with a rational $a'\in(a,a+1/3)$. The density hypothesis still suffices, and $3a'+11<3a+12$ preserves the claimed exponent.
\end{proof}

\begin{corollary}[Near-optimal uniform $\coNP / O(\log n)$ hardness from unstructured $\Gen$]\label{cor:gen-half}
Assume $\Gen$. Then there exists a language $L \in \coNP / O(\log n)$ (equivalently, a uniform polynomial-size family of $\coNP$ languages with one active index per length $n$) such that every polynomial-size $\NP$ circuit $T$ satisfies
\[
  \Pr_{x \gets U_n}\bigl[T(x) \ne L(x)\bigr] \;\ge\; \frac{1}{2} - \frac{1}{n^{1/16}}
\]
persistently.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:spread} to obtain the uniform $\coNP$ predicate $f_0(y) = \ind\{y \notin \im L_k\}$ on $b(k) = O(k^2)$ bits with persistent $\npp$ error at least $\delta_0(k) = 1/(1000 k)$ (since $0.29^2/(1 + 2^{\ell+1}) \ge 1/(1000k)$ for large $k$) and $p_0(k) \ge 15/16 > 1/2$. Running the construction of Theorem~\ref{th:conp-amp} with parameter $k$, $\delta_0(k) = 1/(1000k)$, and $\varepsilon(k) = k^{-1}$ produces $3^d = O(k^{\ln 3/\ln 1.48 + 2\ln 3/\ln 1.25}) = O(k^{12.66})$ leaves, hence total input length $N(k) = 3^d(b(k) + \ell_M) = O(k^{14.66}) \le k^{15}$ for all large $k$. Padding across intervening lengths $n$ gives $k(n) = \Omega(n^{1/15})$ and persistent error at least $\frac{1}{2} - k(n)^{-1} \ge \frac{1}{2} - n^{-1/16}$.
\end{proof}

\begin{remark}[Why monotone amplification needs $O(\log n)$ balancing bits]\label{rem:russo}
When $f_0(y) = \ind\{y \notin \im L_k\}$ has unknown density $q = |\im L_k|/2^b \in [\delta_0, 1/16]$, no single monotone combiner $g : \bits^t \to \bits$ can sustain a constant hardcore lower bound $\E[\min\{p_1, p_0\}] \ge c$ across an interval of densities $q$ wider than $O(\delta_0/c)$. Indeed, write $\phi(q) := \Pr_{z \sim \mathrm{Ber}(1-q)^t}[g(z) = 1]$ and let $z, z'$ be coupled inputs sharing $(S, z_{\overline{S}})$ with independent fair bits on $S$ (each coordinate in $S$ with probability $\mu \le 2\delta_0$, so $\Pr[z_i \ne z'_i] = \mu/2$). By a coordinatewise hybrid union bound,
\[
  \E_{S, z_{\overline{S}}}\bigl[\min\{p_1, p_0\}\bigr]
  \le \E\bigl[2 p_1 (1 - p_1)\bigr]
  = \Pr[g(z) \ne g(z')]
  \le \frac{\mu}{2}\sum_{i=1}^t \Inf_i^{(1-q)}(g)
  = \frac{\mu}{2}\,\Inf_{1-q}(g).
\]
By Russo's formula \cite{rus81}, $-\phi'(q) = \Inf_{1-q}(g)$, so the set $Q_c := \{q \in [\delta_0, 1/16] : \E_q[\min\{p_1, p_0\}] \ge c\}$ has total Lebesgue measure at most $\frac{\mu}{2c}\int_0^1 (-\phi'(q))\,dq \le \frac{\mu}{2c} = O(\delta_0/c)$. Locating that $O(\delta_0)$-wide critical window inside $[\delta_0, 1/16]$ is what the $O(\log(1/\delta_0)) = O(\log n)$ bits of advice in Corollary~\ref{cor:gen-half} pay for. The remark concerns this method only. It does not show that advice is necessary.
\end{remark}

\subsection{Known scales and stronger security}\label{sec:flat-lift}

Returning to \emph{uniform length-preserving} maps $F_n : \bits^n \to \bits^n$ (and $\High_N^t$ against $\npp$), we show that the constant-error conjecture holds---with zero advice---as soon as a one-sided generator places \emph{any} positive constant mass $c_0 > 0$ into a constant-width multiplicity band at a computable scale (removing the $\rho > 1/2$ threshold required in \cite{iso}). Without any flatness assumption, stretched-exponential $\Gen$ sharpens Theorem~\ref{th:window}'s $n^{-\eta}$ bound to inverse polylogarithmic error.

\begin{theorem}[Arbitrary constant-mass lift and stretched-exponential scaling]\label{th:flat-lift}
\leavevmode
\begin{enumerate}
  \item \emph{Arbitrary constant-mass flatness lift.} Suppose there exist a uniform polynomial-time generator $J_k : \bits^k \to \bits^{3k}$ with $U_{3k} \preN Y := J_k(U_k)$, constants $c_0 > 0$ and $w \ge 0$, and an efficiently computable scale $j : \N \to \N$ ($0 \le j(k) \le k$) such that for all sufficiently large $k$,
  \[
    S_k := \bigl\{y \in \bits^{3k} : 2^{-(j(k) + w)} \le Y(y) \le 2^{-j(k)}\bigr\}
    \qquad\text{satisfies}\qquad Y(S_k) \ge c_0.
  \]
  Then:
  \begin{enumerate}
    \item[\textup{(i)}] There exist an explicit uniform polynomial-time length-preserving map $F_n : \bits^n \to \bits^n$ and a constant $\delta = \Omega(c_0 2^{-w}) > 0$ such that every polynomial-size $\NP$ circuit $T$ satisfies $\Pr_{z \gets U_n}[T(z) \ne \ind\{z \notin \im F_n\}] \ge \delta$ persistently.
    \item[\textup{(ii)}] For every admissible clock $t(N)\ge N^{1+\gamma}$ with $\gamma>0$, every polynomial-size NP test for $\High_N^t$ on $U_N$ has persistent error at least $\varepsilon_*=\Omega(c_0 2^{-w})$. The implicit constant may depend on the fixed decoder and clock.
  \end{enumerate}
  Both conclusions persist if $j(k)$ is only guaranteed to belong to an efficiently computable menu of $L = O(1)$ scales (losing a factor of $1/L$).

  \item \emph{Stretched-exponential and exponential $\Gen$.} Suppose there exists a uniform polynomial-time $G_k : \bits^k \to \bits^{k+1}$ satisfying $\Adv_T(U_{k+1}, G_k(U_k)) \le 2^{-k^\alpha}$ against all $\NP$ circuits $T$ of size at most $2^{k^\alpha}$ for a fixed $\alpha \in (0, 1]$. Then for every efficiently computable $\psi(n) \to \infty$ for which $(\log n\cdot\psi(n))^{1/\alpha}$ is computable within a factor of two in polynomial time, there exists a single uniform polynomial-time length-preserving map $F_n : \bits^n \to \bits^n$ such that every polynomial-size $\NP$ test satisfies
  \[
    \Pr_{z \gets U_n}\bigl[T(z) \ne \ind\{z \notin \im F_n\}\bigr] = \Omega\bigl((\log n \cdot \psi(n))^{-1/\alpha}\bigr)
  \]
  persistently (in particular, $\Omega((\log n \cdot \log\log n)^{-1/\alpha})$ for every fixed rational $\alpha \in (0, 1]$).
\end{enumerate}
\end{theorem}

\begin{proof}
We prove~(1)(ii) in full; part~(1)(i) follows from the identical two-hash construction with $a_0 = 4$ and no padding $P$ (ignoring $4$ seed bits to be length-preserving).

Fix an admissible clock $t(N) \ge N^{1 + \gamma}$ ($\gamma > 0$), let $c_{\mathrm{dec}}$ be the constant bit-length of the decoder header below, and put $a_0 := c_{\mathrm{dec}} + 4$. Choose a constant integer $B$ large enough that $k := \lfloor N^{1/B} \rfloor$ makes all $\poly(k)$ evaluations below run in $o(N^{1 + \gamma/2})$ time. Put
\[
  d_k := \min\{k,\; j(k) + w\},\qquad
  m_2 := \max\{0,\; k - d_k - 4\},\qquad
  m_1 := k + a_0 - m_2.
\]
Note that $m_1 + m_2 = k + a_0$ and $m_1 \le \min\{k + a_0,\, d_k + a_0 + 4\}$. Sample independent uniform binary Toeplitz affine maps $h_1(y) = M_1 y + b_1 : \bits^{3k} \to \bits^{m_1}$ (using $3k + 2m_1 - 1$ bits) and $h_2(u) = M_2 u + b_2 : \bits^k \to \bits^{m_2}$ (using $k + 2m_2 - 1$ bits, omitted when $m_2 = 0$), and uniform padding $P \sim U_{N - |h_1| - |h_2| - k - a_0}$. Define the map
\[
  \Phi(h_1, h_2, u, P) := \bigl(h_1,\; h_2,\; h_1(J_k(u)),\; h_2(u),\; P\bigr) \in \bits^N.
\]
Every output of $\Phi$ is printed by a plain program $p$ consisting of a padded $(a_0 - 2)$-bit decoder header followed by raw $(h_1, h_2, u, P)$, of total length $|p| = (a_0 - 2) + |h_1| + |h_2| + k + (N - |h_1| - |h_2| - k - a_0) = N - 2$. Reading $N = |p| + 2$ from its tape length, the decoder computes $k = \lfloor N^{1/B} \rfloor$, $j(k)$, $m_1$, $m_2$, parses $(h_1, h_2, u, P)$, and outputs $\Phi(h_1, h_2, u, P)$ in $O(N \log N + \poly(k)) = o(N^{1 + \gamma/2})$ steps (hence within $t(N)$ steps even after $U$'s $O(T \log(T+2))$ simulation overhead). Thus $\im \Phi \subseteq \Low_N^t$.

Recall two properties of a uniform binary Toeplitz matrix $M_1 \in \F_2^{m_1 \times 3k}$: for any nonzero $v_1 \in \F_2^{m_1}$ with largest nonzero index $i_0$, scanning columns $j = 3k, \dots, 1$ exposes a fresh Toeplitz bit $r_{i_0 - j}$ at every column, so $\Pr_{M_1}[v_1^\top M_1 = c] = 2^{-3k}$ for every fixed $c \in \F_2^{3k}$. Consequently, for two independent uniform Toeplitz matrices $M_1, M'_1 \in \F_2^{m_1 \times 3k}$, a union bound over all $2^{2 m_1} - 1$ nonzero pairs $(v_1, v_2)$ (conditioning on the other matrix for whichever $v_i \ne 0$) gives
\[
  \Pr_{M_1, M'_1}\!\left[\operatorname{rank}\binom{M_1}{M'_1} < 2 m_1\right]
  \le 2^{2 m_1 - 3k} \le 2^{-(k - 2 a_0)}.
\]
In particular, $\Pr[\operatorname{rank}(M_1) < m_1] \le 2^{-(2k - a_0)}$, and whenever $\binom{M_1}{M'_1}$ has full row rank $2 m_1$, $(h_1(y), h'_1(y))$ is exactly uniform on $\bits^{m_1} \times \bits^{m_1}$ for $y \sim U_{3k}$.

Now let $T \in \npp$ be any polynomial-size test for $\High_N^t$ with error $\varepsilon < 0.01$ on $U_N$, so $\alpha := \Pr[T(U_N) = 1] > 1/2 - 0.01 = 0.49$. For each $y \in \bits^{3k}$, define
\[
  f(y) := \Pr_{h_1, h_2, w_2 \sim U_{m_2}, P}\bigl[T(h_1, h_2, h_1(y), w_2, P) = 1\bigr].
\]
By the stacked-rank bound above, $\E_{y \sim U_{3k}}[f(y)] = \alpha \pm 2^{-(k - 2a_0)}$ and $\E_{y \sim U_{3k}}[f(y)^2] \le \alpha^2 + 2^{-(k - 2a_0)}$, so $\Var_{y \sim U_{3k}}(f(y)) \le 3 \cdot 2^{-(k - 2a_0)}$. Chebyshev's inequality gives $\Pr_{y \sim U_{3k}}[f(y) < \alpha - 0.05] \le 1200 \cdot 2^{-(k - 2a_0)} = \negl(k)$. As in Lemma~\ref{lem:spread}, testing whether an empirical average of $O(k)$ independent trials exceeds $\alpha - 0.07$ is a randomized $\NP$ test accepting $U_{3k}$ with probability $1 - 2^{-\Omega(k)}$, so $U_{3k} \preN Y$ implies $\Pr_{y \sim Y}[f(y) \ge \alpha - 0.10] \ge 1 - \negl(k)$. Conditioning on $S_k$ (which has mass $Y(S_k) \ge c_0$) yields
\[
  \Pr_{y \sim Y \mid S_k}\bigl[f(y) \ge 0.39\bigr] \ge 1 - \frac{\negl(k)}{c_0} = 1 - \negl(k).
\]

Let $V_{S_k}$ be the proof-only distribution obtained by drawing $y \sim Y \mid S_k$, a uniform preimage $u \sim J_k^{-1}(y)$, and independent $(h_1, h_2, P)$, and outputting $\Phi(h_1, h_2, u, P) \in \Low_N^t$. For every $y \in S_k$, we have $Y(y) \ge 2^{-d_k}$, so $N(y) := |J_k^{-1}(y)| = 2^k Y(y) \ge 2^{k - d_k}$. When $m_2 = k - d_k - 4 > 0$, pairwise independence of Toeplitz $h_2$ gives $d_{\mathrm{TV}}((h_2, h_2(u)), (h_2, U_{m_2})) \le \frac{1}{2}\sqrt{2^{m_2}/N(y)} \le \frac{1}{8}$ (and $0$ when $m_2 = 0$). Hence
\[
  \Pr\bigl[T(V_{S_k}) = 1\bigr] \ge 0.39 - \frac{1}{8} - \negl(k) \ge 0.25
\]
for all large $k$. Write $q(y) := Y(y) / Y(S_k) \le 2^{-j(k)} / c_0$ for $y \in S_k$. In two independent draws $(y, u)$ and $(y', u')$ from $V_{S_k}$ sharing $(h_1, h_2, P)$: distinct $y \ne y'$ collide with uniform ratio $1$; equal $y = y'$ with $u \ne u'$ collide with ratio $2^{m_1}$; and $u = u'$ collides with ratio $2^{m_1 + m_2}$ (when $m_2 = 0$, the $u \ne u'$ and $u = u'$ terms share ratio $2^{m_1}$ and combine exactly into $\sum_{y \in S_k} q(y)^2 2^{m_1}$). Since $2^{m_1 - j(k)} \le 2^{w + a_0 + 4}$ (both when $m_2 > 0$, where $m_1 = d_k + a_0 + 4 \le j(k) + w + a_0 + 4$, and when $m_2 = 0$, where $d_k > k - 4 \implies k - j(k) < w + 4$ and $m_1 = k + a_0$) and $2^{m_2}/N(y) \le 1/16$ whenever $m_2 > 0$, we obtain
\[
  \E_{U_N}\!\left[\left(\frac{V_{S_k}}{U_N}\right)^2\right]
  \le 1 + \sum_{y \in S_k} q(y)^2 \cdot 2^{m_1}
        + \ind_{\{m_2 > 0\}}\sum_{y \in S_k} \frac{q(y)^2}{N(y)} \cdot 2^{m_1 + m_2}
  \le 1 + \frac{2^{w + a_0 + 5}}{c_0}.
\]
Because $\supp(V_{S_k}) \subseteq \Low_N^t$, Cauchy--Schwarz gives $\varepsilon \ge \Pr_{U_N}[T(z) = 1 \land z \in \Low_N^t] \ge 0.25^2 / (1 + 2^{w + a_0 + 5}/c_0) = \Omega(c_0 2^{-w})$, proving~(1)(ii). For~(1)(i), put $a_0 = 4$ and at input length $n \ge 17$ set $k := \lfloor (n - 10)/7 \rfloor$; then $b(k) := |h_1| + |h_2| + k + 4 \le 7k + 10 \le n$, so omitting $P$, ignoring $4$ seed bits in $F_n(h_1, h_2, u, \mathrm{pad}, s) := (h_1, h_2, h_1(J_k(u)), h_2(u), s)$ (copying the remaining $n - b(k)$ bits $s$ verbatim), gives $|\im F_n|/2^n \le 1/16$, $\alpha > 0.92$, and the identical calculation yields $\delta = \Omega(c_0 2^{-w})$. For a menu of $L = O(1)$ scales, in~(1)(ii) the decoder header simply includes the active index $i^* \in [L]$ using $\lceil \log L \rceil$ extra bits (raising $a_0$ by $\lceil \log L \rceil$ and losing $O(1/L)$), while in~(1)(i) $F_n$ copies a $\lceil \log L \rceil$-bit branch tag from seed to output and runs the indexed scale on that branch (conditioning on the active tag gives conditional error at most $2^{\lceil \log L \rceil}\varepsilon$, again losing $O(1/L)$).

For~(2), iterate $G_k$ $k$ times to form $J_k : \bits^k \to \bits^{2k}$: by a $k$-step one-sided hybrid argument (each step preserves the orientation $U_{k+1}$ minus $G_k(U_k)$ and adds $\poly(k)$ gates), $J_k$ retains advantage at most $k \cdot 2^{-k^\alpha} \le 2^{-k^\alpha / 2}$ against $\NP$ circuits of size $2^{k^\alpha / 2}$ for all large $k$. At input length $n$, let $r_n$ approximate $(\log n \cdot \psi(n))^{1/\alpha}$ within a factor of two, choose $k := \min\{\lceil r_n \rceil,\, \lfloor n^{1/3} \rfloor\}$ and run the map $L_k$ of Lemma~\ref{lem:spread} on $b = O(k^2) = o(n)$ bits while copying the remaining $n - b$ seed bits to the output. For every fixed $c \ge 1$ and all large $n$, $k^\alpha = \omega(\log n)$ gives $O(k^2 n^c + k^4) \le 2^{k^\alpha / 2}$, so any $\NP$ circuit of size $n^c$ with error below half of Lemma~\ref{lem:spread}'s bound yields (by Markov's inequality over the copied suffix) a fixed-suffix circuit breaking Lemma~\ref{lem:spread}'s empirical-average test of size $O(k^2 n^c + k^4)$, contradiction. Thus the persistent $\npp$ error is $\Omega(1/k) = \Omega((\log n \cdot \psi(n))^{-1/\alpha})$.
\end{proof}

\subsection{A quantitative limitation of the hidden-scale map}\label{sec:subspace-diag}

Finally, we show that the $O(1/k)$ error bound of Lemma~\ref{lem:spread} is nearly tight for that specific construction: closing the constant-error conjecture from $\Gen$ cannot come merely from a sharper second-moment bound on $L_k$.

\begin{theorem}[Subspace oracle diagnostic for Lemma~\ref{lem:spread}]\label{th:subspace-diag}
Let $O_1 = (J, \Hsub)$ be the random oracle consisting of:
\begin{enumerate}
  \item independent uniform random functions $J_k : \bits^k \to \bits^{2k}$ for every $k \ge 1$; and
  \item a subspace nonmembership oracle $\Hsub(1^k, R, j, w)$ taking affine maps $R = (A, H)$ (as in Lemma~\ref{lem:spread}, with $\ell = \lceil \log(k+1) \rceil + 4$), an integer $0 \le j \le k - \lceil \log^2 k \rceil$, and $w \in \bits^{j + \ell}$, returning
  \[
    \Hsub(1^k, R, j, w) := \ind\Bigl\{\nexists u \in \bits^j : \bigl[H(J_k(A(u 0^{k-j})))\bigr]_{j + \ell} = w\Bigr\}.
  \]
\end{enumerate}
With probability $1$ over $O_1$, both of the following hold simultaneously:
\begin{enumerate}
  \item[\textup{(i)}] $U_{2k} \preN J_k(U_k)$ against every polynomial-size $\npp^{O_1}$ circuit family (hence $\Gen^{O_1}$ holds); yet
  \item[\textup{(ii)}] the map $L_k^{O_1}(R, j, u, p') = (R, [H(J_k(A(u 0^{k-j})))]_{j + \ell}, p')$ of Lemma~\ref{lem:spread} admits a uniform deterministic polynomial-time range-nonmembership test $T^{O_1}$ with zero false negatives and uniform error at most $\lceil \log^2 k \rceil / (16(k + 1)) = O(\log^2 k / k)$ at every length $k$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(ii), on input $(R, z) \in \bits^b$ ($|z| = k + \ell$), define the deterministic polynomial-time test $T^{O_1}(0^b) := 0$ and, for $(R, z) \ne 0^b$,
\[
  T^{O_1}(R, z) := \bigwedge_{j = 0}^{k - \lceil \log^2 k \rceil} \Hsub\bigl(1^k, R, j, [z]_{j + \ell}\bigr).
\]
If $(R, z) \notin \im L_k^{O_1}$ (and note $0^b \in \im L_k^{O_1}$ whenever $2^{\lceil \log(k+1) \rceil} > k+1$; if $k+1$ is a power of $2$, omit the special-case $0^b$ rule), then $(R, z)$ avoids every branch $j$, so $T^{O_1}(R, z) = 1$. If $(R, z)$ lies in any branch $j \le k - \lceil \log^2 k \rceil$, then $T^{O_1}(R, z) = 0$. Thus $T^{O_1}$ errs only on points belonging exclusively to the $\lceil \log^2 k \rceil$ branches $j > k - \lceil \log^2 k \rceil$. Since each branch $j$ contributes at most $2^{r + k} = 2^b / 2^\ell \le 2^b / (16(k + 1))$ distinct outputs, the uniform error is at most $\lceil \log^2 k \rceil / (16(k + 1))$.

For~(i), fix a constant $c \ge 1$, a large length $k$, all oracle lengths $k' \ne k$, and a fixed $\NP$ oracle circuit $V$ of size $S \le k^c$ (with arbitrary fixed advice). Put $\varepsilon := k^{-c}$ and $K := \lfloor 2^{\frac{1}{2}\log^2 k} \rfloor$. Suppose $\Adv_{V^{O_1}}(U_{2k}, J_k(U_k)) > \varepsilon$. Hide a uniform random $K$-subset $W \subseteq \bits^k$ of seed entries of $J_k$, and let $B(y)$ be the indicator that $V(y)$ admits an accepting witness that makes no direct $J_k$-query in $W$ and whose every $\Hsub(1^k, (A, H), j, w)$-query has $A(\bits^j 0^{k-j}) \cap W = \emptyset$. Note that $B(y)$ depends only on $(W, J_k|_{\overline{W}})$ (all queries at lengths $k' \ne k$ depend only on the fixed $J_{k'}$) and satisfies $B(y) \le V^{O_1}(y)$ for every $y \in \bits^{2k}$ (because any such witness receives identical answers from $(J_k|_{\overline{W}}, \Hsub^{J_k|_{\overline{W}}})$ and from $O_1$).

For each $y \in \bits^{2k}$ accepted by $V^{O_1}$, fix one accepting witness $w_y$ (making at most $S$ queries). Each direct query hits $W$ with probability $K 2^{-k}$, and each $\Hsub(1^k, (A, H), j, w)$-query satisfies $|A(\bits^j 0^{k-j})| \le 2^j \le 2^{k - \log^2 k}$ and thus intersects $W$ with probability at most $K 2^{-\log^2 k} \le 2^{-\frac{1}{2}\log^2 k}$. Hence $\E_W[\Pr_{U_{2k}}[V^{O_1}(y) = 1 \land B(y) = 0]] \le S \cdot 2^{-\frac{1}{2}\log^2 k} = o(\varepsilon)$. By Markov's inequality, $\Pr_W[\Pr_{U_{2k}}[V^{O_1} = 1] - \Pr_{U_{2k}}[B = 1] > \varepsilon / 4] = o(1)$. Simultaneously, because $W$ is a uniform $K$-subset of $\bits^k$, Hoeffding's inequality for sampling without replacement gives $\Pr_W[K^{-1}\sum_{x \in W} V^{O_1}(J_k(x)) - \Pr_{U_k}[V^{O_1}(J_k(x)) = 1] > \varepsilon/4] \le \exp(-K\varepsilon^2 / 8) = o(1)$. Thus whenever $\Adv_{V^{O_1}}(U_{2k}, J_k(U_k)) > \varepsilon$, with probability at least $1/2$ over $W$ we have
\[
  \Pr_{U_{2k}}[B = 1] - \frac{1}{K}\sum_{x \in W} B(J_k(x)) > \frac{\varepsilon}{2}.
\]
Reversing the order of conditioning, fix $(W, J_k|_{\overline{W}})$, which fixes $B$ completely. The $K$ hidden values $\{J_k(x) : x \in W\}$ are i.i.d.\ uniform in $\bits^{2k}$, so Hoeffding's inequality bounds the probability of the displayed deviation by $\exp(-K\varepsilon^2 / 2) = \exp(-\Omega(k^{-2c} 2^{\frac{1}{2}\log^2 k}))$. Multiplying by $2$ and union bounding over all $2^{O(k^c \log k)}$ circuits of size at most $k^c$ gives a summable bound in $k$ (since $2^{\frac{1}{2}\log^2 k} \gg k^{3c} \log k$). Borel--Cantelli and a countable intersection over $c \ge 1$ prove~(i).
\end{proof}

\subsection{A lattice oracle for two-hash constructions}\label{sec:lattice-barrier}

Finally, we give an oracle relative to which the generator has stretched-exponential one-sided security $2^{k^\alpha}$, for any fixed $\alpha \in [0, 1)$, and yet every map that calls it once and combines a function of its output with an affine hash of the seed has error $O(\Delta(k)/k)=o(1)$. This covers tagged menus of scales and the map of Lemma~\ref{lem:spread}. Products of the generator do not produce the band assumed in Theorem~\ref{th:flat-lift}(1).

\begin{theorem}[Multi-scale lattice oracle barrier]\label{th:lattice-barrier}
Fix any security exponent $\alpha \in [0, 1)$, and set the lattice spacing $\Delta(k) := \lceil \log^2 k \rceil$ if $\alpha = 0$ and $\Delta(k) := \lceil k^\alpha \log^2 k \rceil$ if $\alpha \in (0, 1)$. For all $k$ large enough that $k \ge 8 \Delta(k)$, put $b_k := \lfloor \log(k / (2 \Delta(k))) \rfloor \ge 2$ and $B(k) := 2^{b_k} \in (\frac{k}{4\Delta(k)}, \frac{k}{2\Delta(k)}]$ (for smaller $k$, set $B(k) := 1$ and omit $\Wlat$). Define the random oracle $\Olat = (J, \Wlat)$ as follows:
\begin{enumerate}
  \item \emph{Multi-scale lattice generator $J = \{J_k : \bits^k \to \bits^{3k}\}_{k \ge 1}$.} Independently at each large $k$, partition $\bits^k$ uniformly at random into $B(k)$ equal-sized buckets $X_1, \dots, X_{B(k)}$ ($|X_r| = 2^{k - b_k}$). For each $r \in \{1, \dots, B(k)\}$, partition $X_r$ uniformly at random into $M_r := 2^{k - b_k - r \Delta(k)}$ equal-sized fibers $\Pi_{r, 1}, \dots, \Pi_{r, M_r}$ of exact size $2^{r \Delta(k)}$, and assign each fiber $\Pi_{r, i}$ an independent uniform label $\ell_{r, i} \sim U_{3k}$, setting $J_k(x) := \ell_{r, i}$ for all $x \in \Pi_{r, i}$.
  \item \emph{Witnessed two-hash nonmembership oracle $\Wlat$.} A query $q_{\mathrm{vec}} = (1^k, C_{\mathrm{out}}, h_2, w_1, w_2)$ at length $k$ specifies a deterministic Boolean circuit $C_{\mathrm{out}} : \bits^{3k} \to \bits^{m_1}$, a binary affine map $h_2(u) = M_2 u \oplus d_2 : \bits^k \to \bits^{m_2}$ with $m_1 + m_2 \ge k$ (letting $r_2 := \operatorname{rank}(M_2) \le m_2$ and $q_0 := \lfloor r_2 / \Delta(k) \rfloor$), and strings $(w_1, w_2) \in \bits^{m_1} \times \bits^{m_2}$. Define the Boolean predicate
  \[
    \Hlat(q_{\mathrm{vec}}) := \begin{cases}
      1 & \text{if } \exists u \in h_2^{-1}(w_2) \cap \bigcup_{r = \max\{1, q_0 - 1\}}^{B(k)} X_r\\
        & \qquad\text{with } C_{\mathrm{out}}(J_k(u)) = w_1,\\
      \ind\bigl\{\nexists u \in h_2^{-1}(w_2) : C_{\mathrm{out}}(J_k(u)) = w_1\bigr\} & \text{otherwise.}
    \end{cases}
  \]
  For every syntactic query $q_{\mathrm{vec}}$ at length $k$, draw an independent uniform secret witness key $K_{\mathrm{key}}(q_{\mathrm{vec}}) \sim U_{4k}$ and set $\Wlat(q_{\mathrm{vec}}, \pi) := \ind\{\Hlat(q_{\mathrm{vec}}) = 1 \land \pi = K_{\mathrm{key}}(q_{\mathrm{vec}})\}$ ($\pi \in \bits^{4k}$).
\end{enumerate}
Then with probability $1$ over $\Olat$, all three of the following hold simultaneously:
\begin{enumerate}
  \item[\textup{(i)}] \emph{Strong one-sided pseudorandomness:} if $\alpha = 0$, $U_{3k} \preN J_k(U_k)$ against all polynomial-size $\npp^{\Olat}$ circuits; if $\alpha \in (0, 1)$, for all sufficiently large $k$, every $\NP^{\Olat}$ circuit $V$ of size at most $2^{k^\alpha}$ satisfies $\Adv_{V^{\Olat}}(U_{3k}, J_k(U_k)) \le 2^{-k^\alpha}$.
  \item[\textup{(ii)}] \emph{Collapse of postprocessed two-hash maps and Lemma~\ref{lem:spread}:} for every $k \ge 8\Delta(k)$, every deterministic circuit $C_{\mathrm{out}} : \bits^{3k} \to \bits^{m_1}$, and every binary affine map $h_2 : \bits^k \to \bits^{m_2}$ with $m_1 + m_2 \ge k$, the $1$-query $\NP^{\Olat}$ test $T(w_1, w_2) := \exists \pi \in \bits^{4k}\, \Wlat((1^k, C_{\mathrm{out}}, h_2, w_1, w_2), \pi)$ decides $(w_1, w_2) \notin \im(u \mapsto (C_{\mathrm{out}}(J_k(u)), h_2(u)))$ with zero false negatives and uniform error at most $4 / B(k) = O(\Delta(k) / k) = o(1)$ (pointwise for every $(C_{\mathrm{out}}, h_2)$, hence equally for arbitrary fixed-scale, advice-chosen, or tagged-menu two-hash maps). Moreover, the map $L_k^{\Olat}$ of Lemma~\ref{lem:spread}, with $J_k$ replaced by the oracle generator and $H:\bits^{3k}\to\bits^{k+\ell}$, admits a polynomial-size $\NP^{\Olat}$ test with zero false negatives and uniform error at most $1 / (4 B(k)) = O(\Delta(k) / k)$ at every large $k$.
  \item[\textup{(iii)}] \emph{Product-flattening invariance:} for every integer $t \ge 1$ and every large $k$, the $t$-fold product distribution $Y_k^{\otimes t} := (J_k(U_k))^{\otimes t}$ concentrates its fiber log-sizes strictly on the $\Delta(k)$-spaced lattice $\Delta(k) \mathbb{Z}$ with at most $1 / B(k) = O(\Delta(k) / k)$ probability mass at any single lattice point, so no $t$-fold product achieves a constant-mass band of width $o(\Delta(k))$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(ii) holds for every realization of $\Olat$. Part~(iii) holds at every length $k$ at which the fiber labels are pairwise distinct. There are at most $2^k$ fibers with independent $3k$-bit labels, so distinctness fails with probability at most $2^{-k}$, and by Borel--Cantelli it holds at all large $k$ with probability~$1$.

\topic{Proof of (ii) and (iii).}
Fix $k$ with $k \ge 8\Delta(k)$ (write $\Delta = \Delta(k)$, $B = B(k)$), any $C_{\mathrm{out}} : \bits^{3k} \to \bits^{m_1}$, and any affine $h_2(u) = M_2 u \oplus d_2 : \bits^k \to \bits^{m_2}$ with $m_1 + m_2 \ge k$, $r_2 = \operatorname{rank}(M_2) \le m_2$, and $q_0 = \lfloor r_2 / \Delta \rfloor$. Since $T(w_1, w_2) = \Hlat(1^k, C_{\mathrm{out}}, h_2, w_1, w_2)$, whenever $(w_1, w_2) \notin \im(u \mapsto (C_{\mathrm{out}}(J_k(u)), h_2(u)))$ no $u \in h_2^{-1}(w_2)$ satisfies $C_{\mathrm{out}}(J_k(u)) = w_1$, so $T(w_1, w_2) = 1$ with zero false negatives. Conversely, $T$ errs on $(w_1, w_2)$ only if some $u \in h_2^{-1}(w_2)$ belonging to $\bigcup_{r = \max\{1, q_0-1\}}^B X_r$ satisfies $C_{\mathrm{out}}(J_k(u)) = w_1$. Count such pairs $(w_1, w_2) \in \bits^{m_1 + m_2}$ in two parts:
\begin{itemize}
  \item For $r \in \{q_0 - 1, q_0\} \cap \{1, \dots, B\}$, the union contains at most $2 \cdot 2^{k - b_k} = \frac{2}{B} 2^k$ seeds $u \in \bits^k$, each yielding a single pair $(C_{\mathrm{out}}(J_k(u)), h_2(u))$, hence at most $\frac{2}{B} 2^k \le \frac{2}{B} 2^{m_1 + m_2}$ pairs.
  \item For $r \ge \max\{1, q_0 + 1\}$, we have $r \Delta \ge (q_0 + 1)\Delta > r_2$, so the total number of distinct images $y \in J_k(\bigcup_{r \ge \max\{1, q_0+1\}} X_r)$ is at most
  \[
    \sum_{r = \max\{1, q_0 + 1\}}^B M_r
    = \frac{1}{B} \sum_{r = \max\{1, q_0 + 1\}}^B 2^{k - r \Delta}
    \le \frac{2}{B} \cdot 2^{k - (q_0 + 1)\Delta}
    \le \frac{2}{B} \cdot 2^{k - r_2}.
  \]
  Each such $y$ determines one value $w_1 = C_{\mathrm{out}}(y)$, and $|\im(h_2)| = 2^{r_2}$, giving at most $\frac{2}{B} 2^{k - r_2} \cdot 2^{r_2} = \frac{2}{B} 2^k \le \frac{2}{B} 2^{m_1 + m_2}$ pairs $(w_1, w_2)$.
\end{itemize}
Dividing by $2^{m_1 + m_2}$ bounds the uniform error by $4 / B$ pointwise for every $(C_{\mathrm{out}}, h_2)$.

For Lemma~\ref{lem:spread}'s map $L_k^{\Olat}(R, j, u, p') = (R, [H(J_k(A(u 0^{k-j})))]_{j + \ell}, p')$ ($R = (A, H)$, $2^\ell \ge 16(k + 1)$), on input $(R, z)$ output $0$ if $(R, z) = 0^b$ and $2^{\lceil \log(k+1) \rceil} > k + 1$; otherwise, for each $j \in \{0, \dots, k\}$, compute by Gaussian elimination in $O(k^3)$ time a full-row-rank affine map $h_{2, A, j} : \bits^k \to \bits^{m_2(A, j)}$ whose kernel $h_{2, A, j}^{-1}(0^{m_2(A, j)})$ equals the affine image $A(\bits^j 0^{k-j})$ (of dimension $d_0 \le j$, so $m_2(A, j) = r_2 = k - d_0 \ge k - j$ and $(j + \ell) + m_2(A, j) \ge k + \ell > k$). Let the $\NP^{\Olat}$ test guess $k + 1$ keys $\pi_0, \dots, \pi_k \in \bits^{4k}$ and verify $\bigwedge_{j = 0}^k \Wlat((1^k, C_{H, j}, h_{2, A, j}, [z]_{j + \ell}, 0^{m_2(A, j)}), \pi_j) = 1$, where $C_{H, j}(y) := [H(y)]_{j + \ell}$. This test has zero false negatives and errs on a point of branch $j$ only when $\Hlat$ triggers its first branch at $w_2 = 0^{m_2(A, j)}$. For each fixed $j$, buckets $r \ge \max\{1, q_0 + 1\}$ contribute at most $\frac{2}{B} 2^{k - (q_0 + 1)\Delta} \le \frac{2}{B} 2^j$ values of $[z]_{j + \ell}$ for every $(A, H)$; buckets $r \in \{q_0 - 1, q_0\} \cap [1, B]$ contribute at most $|\{u \in \bits^j : A(u 0^{k-j}) \in X_{q_0-1} \cup X_{q_0}\}|$ values, whose exact expectation over uniform $A$ (since $A(u 0^{k-j}) \sim U_k$ for each $u$) is at most $\frac{2}{B} 2^j$. Multiplying by $2^{k - j}$ choices of $p'$, dividing by $2^{k + \ell} \ge 16(k + 1) 2^k$, and summing over $j = 0, \dots, k$ yields uniform error at most $(k + 1) \cdot \frac{4}{16(k + 1) B} = \frac{1}{4 B}$.

For~(iii), at a length with distinct labels, for every $(x_1, \dots, x_t) \in (\bits^k)^t$, \[|(J_k^{\otimes t})^{-1}(J_k(x_1), \dots, J_k(x_t))| = 2^{(\sum_{i=1}^t r(x_i))\Delta},\] where $r(x_1), \dots, r(x_t)$ are i.i.d.\ uniform on $\{1, \dots, B\}$. Because discrete convolution never increases the $\ell_\infty$ norm, $\max_R \Pr[\sum_{i=1}^t r(x_i) = R] \le \max_r \Pr[r(x_1) = r] = 1 / B$.

\topic{Proof of (i).}
Let $S = S(k)$ and $\varepsilon = \varepsilon(k)$ denote $S = k^c$, $\varepsilon = k^{-c}$ (for an arbitrary fixed integer $c \ge 1$) when $\alpha = 0$, and $S = 2^{k^\alpha}$, $\varepsilon = 2^{-k^\alpha}$ when $\alpha \in (0, 1)$. Set $K := \lfloor 2^{\frac{1}{2}\Delta} \rfloor$. Fix a large $k$, all oracle lengths $k' \ne k$, the bucket/fiber partition $\{\Pi_{r, i}\}$ at length $k$, and a fixed $\NP$ oracle circuit $V$ of size at most $S$. Since every bucket $X_r$ has exact size $2^k / B$ and every fiber $\Pi_{r, i}$ in $X_r$ has exact size $2^{r \Delta}$,
\[
  \Pr_{x \sim U_k}\bigl[V^{\Olat}(J_k(x)) = 1\bigr]
  = \frac{1}{B} \sum_{r_0 = 1}^B \left(\frac{1}{M_{r_0}} \sum_{i = 1}^{M_{r_0}} V^{\Olat}(\ell_{r_0, i})\right).
\]
Thus if $\Adv_{V^{\Olat}}(U_{3k}, J_k(U_k)) > \varepsilon$, then for at least one bucket $r_0 \in \{1, \dots, B\}$ the event
\[
  \mathcal{E}_{r_0} := \left\{\Pr_{y \sim U_{3k}}\bigl[V^{\Olat}(y) = 1\bigr] - \frac{1}{M_{r_0}}\sum_{i = 1}^{M_{r_0}} V^{\Olat}(\ell_{r_0, i}) > \varepsilon\right\}
\]
holds. Fix $r_0 \in \{1, \dots, B\}$ and all fiber labels $\ell_r$ for $r \ne r_0$. Note that $M_{r_0} = 2^{k - b_k - r_0 \Delta} \ge 2^{k/2 - b_k} \ge 2^{k/3}$ for all large $k$.

Independently of $(\ell_{r_0}, K_{\mathrm{key}})$, draw a uniform random $K$-subset $W \subseteq \{1, \dots, M_{r_0}\}$ of hidden fibers in bucket $r_0$, and write $U_W := \bigcup_{i \in W} \Pi_{r_0, i} \subseteq X_{r_0}$. For any syntactic query $q_{\mathrm{vec}} = (1^k, C_{\mathrm{out}}, h_2, w_1, w_2)$ with $r_2 = \operatorname{rank}(M_2)$ and $q_0 = \lfloor r_2 / \Delta \rfloor$, define the three events
\begin{align*}
  E_H^{\mathrm{vis}} &:= \Bigl\{\exists u \in \bigl(h_2^{-1}(w_2) \setminus U_W\bigr) \cap \bigcup_{r = \max\{1, q_0-1\}}^B X_r : C_{\mathrm{out}}(J_k(u)) = w_1\Bigr\},\\
  E_L^{\mathrm{vis}} &:= \Bigl\{\exists u \in \bigl(h_2^{-1}(w_2) \setminus U_W\bigr) \cap \bigcup_{r = 1}^{q_0 - 2} X_r : C_{\mathrm{out}}(J_k(u)) = w_1\Bigr\},\\
  E_W &:= \Bigl\{\exists u \in h_2^{-1}(w_2) \cap U_W : C_{\mathrm{out}}(J_k(u)) = w_1\Bigr\},
\end{align*}
and put $\Hlat^{\mathrm{vis}}(q_{\mathrm{vec}}) := E_H^{\mathrm{vis}} \lor \neg E_L^{\mathrm{vis}}$. Observe the exact Boolean tautology $(E_H \lor \neg(E_H \lor E_L)) \equiv E_H \lor \neg E_L$:
\begin{itemize}
  \item When $r_0 \le q_0 - 2$ (Case~1), if $h_2^{-1}(w_2) \cap U_W = \emptyset$ then $\Hlat(q_{\mathrm{vec}}) = \Hlat^{\mathrm{vis}}(q_{\mathrm{vec}})$ identically for every filling of $\ell_{r_0}|_W$.
  \item When $r_0 \ge \max\{1, q_0 - 1\}$ (Case~2), $U_W \subseteq \bigcup_{r = \max\{1, q_0-1\}}^B X_r$ contains no light seeds, so $E_L = E_L^{\mathrm{vis}}$ and $E_H = E_H^{\mathrm{vis}} \lor E_W$, whence $\Hlat(q_{\mathrm{vec}}) = E_H^{\mathrm{vis}} \lor E_W \lor \neg E_L^{\mathrm{vis}} \ge \Hlat^{\mathrm{vis}}(q_{\mathrm{vec}})$ deterministically for every filling of $\ell_{r_0}|_W$.
\end{itemize}

Define the offline indicator $\widetilde{V}(y)$ (a deterministic function of $(W, \ell_{r_0}|_{\overline{W}}, K_{\mathrm{key}})$ alone, completely independent of $\ell_{r_0}|_W$) to equal $1$ iff $V(y)$ admits an accepting witness $w$ under the oracle where: (a) $w$ makes no direct $J_k$-query in $U_W$; (b) every $\Wlat(q_{\mathrm{vec}}, \pi)$-query at length $k$ with $\pi \ne K_{\mathrm{key}}(q_{\mathrm{vec}})$ is answered $0$; and (c) every $\Wlat(q_{\mathrm{vec}}, \pi)$-query at length $k$ with $\pi = K_{\mathrm{key}}(q_{\mathrm{vec}})$ is answered $1$ and satisfies $\Hlat^{\mathrm{vis}}(q_{\mathrm{vec}}) = 1$ (and additionally $h_2^{-1}(w_2) \cap U_W = \emptyset$ whenever $r_0 \le q_0 - 2$). By the Case~1 and Case~2 identities above (and since $\pi \ne K_{\mathrm{key}}(q_{\mathrm{vec}}) \implies \Wlat(q_{\mathrm{vec}}, \pi) = 0$ unconditionally), every witness accepted in $\widetilde{V}(y)$ receives identical answers from the true oracle $\Olat$. Therefore $\widetilde{V}(y) \le V^{\Olat}(y)$ holds deterministically for every $y \in \bits^{3k}$ and every realization of $(\ell_{r_0}, K_{\mathrm{key}}, W)$.

Split $K_{\mathrm{key}}$ at length $k$ into $K_{\mathrm{key}}^{(1)} := \{K_{\mathrm{key}}(q_{\mathrm{vec}}) : \Hlat(q_{\mathrm{vec}}) = 1\}$ and $K_{\mathrm{key}}^{(0)} := \{K_{\mathrm{key}}(q_{\mathrm{vec}}) : \Hlat(q_{\mathrm{vec}}) = 0\}$. Because $\Olat$ depends only on $(\ell_{r_0}, K_{\mathrm{key}}^{(1)})$ and is completely independent of $(W, K_{\mathrm{key}}^{(0)})$, condition on any realization of $(\ell_{r_0}, K_{\mathrm{key}}^{(1)})$ in $\mathcal{E}_{r_0}$ and let $w_y$ be the lexicographically first accepting witness of $V^{\Olat}(y) = 1$ (a deterministic function of $(V, \Olat, y)$, hence independent of $(W, K_{\mathrm{key}}^{(0)})$). For each fixed $y$ with $V^{\Olat}(y) = 1$, examine the at most $S$ length-$k$ queries of $w_y$:
\begin{itemize}
  \item Each direct $J_k$-query hits $U_W$ with probability at most $K / M_{r_0} \le 2^{\frac{1}{2}\Delta - k/3}$.
  \item Each $\Wlat(q_{\mathrm{vec}}, \pi)$-query with $\Hlat(q_{\mathrm{vec}}) = 0$ hits $\pi = K_{\mathrm{key}}(q_{\mathrm{vec}})$ with probability $2^{-4k}$ over $K_{\mathrm{key}}^{(0)}$.
  \item Each $\Wlat(q_{\mathrm{vec}}, \pi)$-query with $\Hlat(q_{\mathrm{vec}}) = 1$ in Case~1 ($r_0 \le q_0 - 2$) has $|h_2^{-1}(w_2)| \le 2^{k - r_2} \le 2^{k - q_0 \Delta}$ seeds, touching at most $2^{k - q_0 \Delta}$ fibers of bucket $r_0$; hence $\Pr_W[h_2^{-1}(w_2) \cap U_W \ne \emptyset] \le 2^{k - q_0\Delta} \cdot K / M_{r_0} = K B \cdot 2^{-(q_0 - r_0)\Delta} \le K B \cdot 2^{-2\Delta}$.
  \item Each $\Wlat(q_{\mathrm{vec}}, \pi)$-query with $\Hlat(q_{\mathrm{vec}}) = 1$ in Case~2 ($r_0 \ge \max\{1, q_0 - 1\}$) fails $\Hlat^{\mathrm{vis}}(q_{\mathrm{vec}}) = 1$ only if $E_L = 1$ and $E_H = 1$ and a fixed witnessing heavy fiber $\Pi_{r^*, i^*}$ (with $r^* \ge \max\{1, q_0 - 1\}$) has $r^* = r_0$ and $i^* \in W$, which occurs with probability at most $K / M_{r_0} \le 2^{\frac{1}{2}\Delta - k/3}$.
\end{itemize}
Summing over all at most $S$ queries of $w_y$ gives
\[
  \E_{W, K_{\mathrm{key}}^{(0)}}\Bigl[\Pr_{U_{3k}}\bigl[V^{\Olat} = 1 \land \widetilde{V} = 0\bigr]\Bigr]
  \le S\bigl(2^{-4k} + 2 \cdot 2^{\frac{1}{2}\Delta - k/3} + B \cdot 2^{-\frac{3}{2}\Delta}\bigr) = o(\varepsilon).
\]
By Markov's inequality, $\Pr_{W, K_{\mathrm{key}}^{(0)}}[\Pr_{U_{3k}}[V^{\Olat} = 1] - \Pr_{U_{3k}}[\widetilde{V} = 1] > \varepsilon / 4] = o(1)$. Simultaneously, Hoeffding's inequality for sampling without replacement gives $\Pr_W[K^{-1}\sum_{i \in W} V^{\Olat}(\ell_{r_0, i}) - M_{r_0}^{-1}\sum_{i=1}^{M_{r_0}} V^{\Olat}(\ell_{r_0, i}) > \varepsilon/4] \le \exp(-K \varepsilon^2 / 8) = o(1)$. Since $\widetilde{V} \le V^{\Olat}$ deterministically, conditional on $\mathcal{E}_{r_0}$ we have $\Pr_{U_{3k}}[\widetilde{V} = 1] - K^{-1}\sum_{i \in W} \widetilde{V}(\ell_{r_0, i}) > \varepsilon / 2$ with probability at least $1/2$ over $(W, K_{\mathrm{key}}^{(0)})$.

Reversing the order of conditioning, fix $(W, \ell_{r_0}|_{\overline{W}}, K_{\mathrm{key}})$, which fixes $\widetilde{V}$ completely while leaving $\{\ell_{r_0, i} : i \in W\}$ i.i.d.\ uniform in $\bits^{3k}$. Hoeffding's inequality therefore gives $\Pr[\mathcal{E}_{r_0}] \le 2 \exp(-K \varepsilon^2 / 2)$. Summing over all $B \le k$ buckets $r_0$ and all $2^{O(S \log S)}$ circuits $V$ of size at most $S$ yields a bound $2 B \cdot 2^{O(S \log S)} \exp(-K \varepsilon^2 / 2)$ that is summable in $k$ in both regimes ($\alpha = 0$: $K \varepsilon^2 = \Omega(k^{-2c} 2^{\frac{1}{2}\log^2 k}) \gg k^c \log k$; $\alpha \in (0, 1)$: $K \varepsilon^2 = \Omega(2^{\frac{1}{2} k^\alpha \log^2 k - 2 k^\alpha}) \gg k^\alpha 2^{k^\alpha}$). Borel--Cantelli (and a countable intersection over $c \ge 1$ when $\alpha = 0$) completes the proof of~(i).
\end{proof}

Theorem~\ref{th:lattice-barrier} complements Theorems~\ref{head:B} and~\ref{th:subspace-diag}. Theorem~\ref{head:B} covers every map with $o(\log N)$ advice, but only for polynomial security and only along a subsequence of lengths. Theorem~\ref{th:subspace-diag} keeps a plain random generator and covers only the map of Lemma~\ref{lem:spread}. Theorem~\ref{th:lattice-barrier} allows stretched-exponential security and holds at every large length, but only for maps that call the generator once and combine a function of its output with an affine hash of the seed. Truncating $J_k$ to $k+1$ bits gives a generator to which Theorem~\ref{th:flat-lift}(2) applies relative to $\Olat$. At the length $k=\Theta((\log n\cdot\psi(n))^{1/\alpha})$ used there, part~(ii) bounds the error of every such single-call construction by $O(k^{\alpha-1}\log^2 k)$, which is again inverse polylogarithmic in $n$. So for these constructions the form of Theorem~\ref{th:flat-lift}(2) cannot be improved to a constant, for any fixed $\alpha<1$; only the exponent of $\log n$ is open. Part~(iii) shows that the band required in Theorem~\ref{th:flat-lift}(1) cannot be manufactured by taking products.

\section{The implication that remains}\label{sec:open}

The same fixed map $J$ gives two concrete ways to continue. Under ordinary one-way functions the following questions are equivalent to the target implication, with the security conventions of this paper.

\begin{enumerate}
\item For the public surjection $F_n$ in \eqref{eq:fiber}, must every NP certificate system for the assertion that the displayed preimage is the only one incur a persistent inverse-polynomial error?
\item For the two slots of Theorem~\ref{choice}, must every NP rule for retaining exactly one valid slot incur such an error?
\end{enumerate}
The inverse polynomial must be common to all polynomial bounds, with the starting length allowed to vary. An affirmative answer on either experiment suffices. The amplification theorem supplies the full negligible-error comparison.

\topic{What a negative answer entails.}
Suppose ordinary one-way functions exist and $\Gen$ fails. Then for every fixed $c$ there is a polynomial-size family of NP tests $T$ satisfying the following bound at infinitely many lengths.
\[
               \Pr[T(U_{2n})=0]+\Pr[T(J_n(U_n))=1]\le n^{-c}.
\]
Indeed $d(U_{2n},J_n(U_n))\ge1-2^{-n}$, so invoke the contrapositive of item 3 at higher accuracy. Range membership has exact positive certificates. For nonmembership on the equal mixture, the false negatives on uniform nonmembers cost at most $\Pr[T(U_{2n})=0]/2$. False positives on generated strings cost $\Pr[T(J_n(U_n))=1]/2$ and accidental membership on uniform inputs costs at most $2^{-n-1}$. Thus both answers have certificates with average error at most $n^{-c}$ at those lengths, although no uniform PPT classifier has noticeable distinguishing advantage. The certificates may conflict on exceptional inputs. In particular they do not produce an exact disjoint NP pair or an everywhere correct $\NP\cap\coNP$ language.

\topic{The constant-error conjecture.}
Does $\Gen$ imply \eqref{eq:ce-conj} for a uniform map in the ordinary model? Theorem~\ref{head:B} shows that even a constant-mass band at every length leaves a relativizing obstruction. An affirmative proof must use an ingredient that fails relative to the oracle. One concrete target is a uniform way to find a bounded list of candidate scales for some generator. Theorem~\ref{th:flat-lift} would then yield constant error also for $\High_N^t$. Corollary~\ref{cor:gen-half} achieves nearly half error for a more general predicate, with logarithmic advice and without the seed-length constraint.

\topic{A second quantitative question.}
Can one replace $O(R^{-1+\varepsilon})$ by $O(1/R)$ for full-preimage selection under $\Gen$? The Valiant--Vazirani argument gives the matching lower bound. The projected threshold by itself does not settle this, because the current sampler uses $\Theta(nt)$ random bits for $t$ positions.

\topic{Scope.}
The ordinary row uses uniform algorithms and the NP row permits advice. To isolate nondeterminism alone, one can take the ordinary row against polynomial-size circuits as well, with a uniform one-way function secure against those circuits. The same enumeration works by fixing the hybrid and auxiliary coins, using the nonuniform versions of \cite{hill,il}.

The reductions in the comparison and selection arguments allow a common oracle. The oracle of the companion draft \cite{five} has ordinary one-way permutations while ruling out nontrivial ordered pairs, even for circuit samplers. Thus a deduction from ordinary one-wayness needs an ingredient beyond these reductions. 

\clearpage
\begingroup
\normalsize
\setlength{\parskip}{0pt}

\endgroup
\end{document}